\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,decorations.pathmorphing}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem*{theoremA}{Theorem A (Half-Defect Theorem)}
\newtheorem*{theoremB}{Theorem B (harmonic representatives)}
\newtheorem*{theoremC}{Theorem C (pants and ideal triangles)}
\newtheorem*{alternative}{Finite alternative}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\scl}{\textnormal{scl}}

\newcommand{\area}{\textnormal{area}}

\newcommand{\Did}{D_\Delta}
\newcommand{\Ghat}{\widehat{G}}
\newcommand{\Phihat}{\widehat{\varphi}}
\newcommand{\phat}{\widehat{\psi}}
\newcommand{\tM}{\widetilde{M}}
\newcommand{\bM}{\partial\widetilde{M}}
\newcommand{\cM}{\overline{\widetilde{M}}}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\bnorm}[1]{\|[\delta #1]\|_\infty}

\tikzset{
  dir/.style={postaction={decorate},decoration={markings,mark=at position .55 with {\arrow{Stealth[length=2.4mm,width=1.9mm]}}}},
  edge/.style={line width=1.4pt,teal!70!black,dir},
  cuff/.style={line width=1.4pt,red!65!black,dir},
}

\title{The half-defect theorem}
\author{Danny Calegari}
\address{Department of Mathematics, University of Chicago, Chicago, Illinois, 60637}

\begin{document}

\begin{abstract}
Let $\varphi$ be a homogeneous quasimorphism on a group $G$. Every function at bounded distance
from $\varphi$ has defect at least $D(\varphi)/2$. We show that this bound is attained;
equivalently, the class $[\delta\varphi]$ in bounded cohomology has Gromov norm exactly
$D(\varphi)/2$. This answers a question of Burger and the author (Problem 18.24 in the Kourovka
Notebook). We give three proofs. One of them builds the minimizer explicitly, by averaging $\varphi$
along random walks, and gives a new proof that in negative curvature a pair of pants with geodesic
boundary is ``worth'' exactly two ideal triangles.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{Quasimorphisms and their defects}

Let $G$ be a group. A {\em quasimorphism} is a function $\varphi:G \to \R$ that is a
homomorphism up to a bounded error; i.e.\ for which the {\em defect}
$$D(\varphi):=\sup_{g,h \in G} |\varphi(gh)-\varphi(g)-\varphi(h)|$$
is finite. Bounded functions and homomorphisms to $\R$ are quasimorphisms, and so are their sums;
the interesting quasimorphisms are the ones that are not of this form. A quasimorphism is {\em
homogeneous} if $\varphi(g^n)=n\varphi(g)$ for all $g \in G$ and all integers $n$. Every
quasimorphism $\psi$ is at bounded distance from exactly one homogeneous quasimorphism
$\bar{\psi}$, its {\em homogenization}, given by the formula $\bar{\psi}(g) =
\lim_{n\to\infty} \psi(g^n)/n$. So we can think of homogeneous quasimorphisms as canonical
representatives of quasimorphisms up to bounded error.

The oldest example is Poincar\'e's rotation number. Let $\widetilde{G}$ be the group of
homeomorphisms of $\R$ that commute with the translation $x \to x+1$; i.e.\ the group of lifts of
orientation-preserving homeomorphisms of the circle. Then
$$\widetilde{\textnormal{rot}}(f):=\lim_{n \to \infty} f^n(0)/n$$
is a homogeneous quasimorphism on $\widetilde{G}$, and its defect is exactly $1$
(\cite{Calegari_scl} Proposition~2.92). Other examples come from counting subwords in free groups
(Brooks \cite{Brooks}), from integrating $1$-forms along closed geodesics in closed hyperbolic
manifolds (Barge--Ghys \cite{Barge_Ghys_surfaces}; see \cite{Calegari_scl} \S~2.3.1), and from
many other sources; see \S~\ref{subsection:context}.

Homogenization does not lose much information, but it might increase the defect, by (at most) a
factor of $2$: $D(\bar{\psi}) \le 2D(\psi)$ for every quasimorphism $\psi$. This inequality is due to
Bavard (\cite{Bavard} \S~3.6; see also \cite{Calegari_scl} Lemma~2.58), and we prove it in
\S~\ref{subsection:statement}. The rotation number shows that the factor of two can really occur.
If we set $\psi(f):=\lfloor f(0) \rfloor + 1/2$ then $\psi$ is at bounded distance from
$\widetilde{\textnormal{rot}}$; but if $g(0)=m+a$ with $m\in\Z$ and $0\le a<1$ then
$fg(0) = m + f(a)$ and $f(0) \le f(a) < f(0)+1$, so that
$$\lfloor fg(0) \rfloor - \lfloor f(0) \rfloor - \lfloor g(0)\rfloor \in \lbrace 0,1 \rbrace$$
and therefore $D(\psi)\le 1/2$, which is half the defect of $\widetilde{\textnormal{rot}}$.
This is the bounded cohomology statement behind the Milnor--Wood
inequality \cite{Milnor,Wood}; see e.g.\ \cite{Ghys_circle} or \cite{Frigerio} Theorem~12.15.

\subsection{Pants and triangles}\label{subsection:measures}

What does the defect measure? Here is one way to think about it. Let $X$ be a space with
$\pi_1(X)=G$ (for instance, a presentation complex). Two elements $g,h\in G$ determine a map from a
pair of pants $P$ to $X$ taking the three boundary components of $P$ (with their boundary
orientations) to loops representing $g$, $h$ and $(gh)^{-1}$. A homogeneous quasimorphism is
constant on conjugacy classes (Lemma~\ref{lemma:class_function}), so it is really a function on
free homotopy classes of loops, and the number
$$\varphi(g)+\varphi(h)+\varphi((gh)^{-1}) = \varphi(g)+\varphi(h)-\varphi(gh)$$
depends only on the boundary of the pants. Thus $D(\varphi)$ is the largest ``value'' that
$\varphi$ assigns to a pair of pants in $X$.

A function $\psi$ that is not constant on conjugacy classes can only be evaluated on {\em based}
loops. The expression $\psi(g)+\psi(h)-\psi(gh)$ is naturally attached to a triangle in the Cayley
graph of $G$ with vertices $1$, $g$, $gh$, whose sides (read from vertex to vertex) are $g$, $h$
and $(gh)^{-1}$. Thus $D(\psi)$ is the largest value that $\psi$ assigns to a triangle. See
Figure~\ref{figure:pants_triangle}.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\begin{scope}
  \fill[teal!10] (3,0) arc[start angle=0,end angle=180,x radius=3,y radius=1.8]
     -- (-1.75,0) arc[start angle=180,end angle=0,radius=0.55]
     -- (0.65,0) arc[start angle=180,end angle=0,radius=0.55] -- cycle;
  \fill[teal!22] (3,0) arc[start angle=0,end angle=-180,x radius=3,y radius=1.8]
     -- (-1.75,0) arc[start angle=180,end angle=360,radius=0.55]
     -- (0.65,0) arc[start angle=180,end angle=360,radius=0.55] -- cycle;
  \draw[cuff] (0,0) ++(-60:3 and 1.8) arc[start angle=-60,end angle=300,x radius=3,y radius=1.8];
  \draw[cuff] (-1.2,0) ++(120:0.55) arc[start angle=120,end angle=-240,radius=0.55];
  \draw[cuff] (1.2,0) ++(120:0.55) arc[start angle=120,end angle=-240,radius=0.55];
  \draw[dashed,gray] (-3,0)--(-1.75,0) (-0.65,0)--(0.65,0) (1.75,0)--(3,0);
  \node at (-1.2,0) {$g$};
  \node at (1.2,0) {$h$};
  \node[red!65!black] at (2.6,1.55) {$(gh)^{-1}$};
  \node at (0,-2.35) {$\varphi(g)+\varphi(h)-\varphi(gh)$};
\end{scope}
\begin{scope}[shift={(5.2,-1.1)}]
  \coordinate (a) at (0,0); \coordinate (b) at (3.4,0); \coordinate (c) at (2.3,2.4);
  \fill[teal!10] (a)--(b)--(c)--cycle;
  \draw[edge] (a)--(b) node[midway,below=2pt] {$g$};
  \draw[edge] (b)--(c) node[midway,right=2pt] {$h$};
  \draw[edge] (c)--(a) node[midway,above left=1pt] {$(gh)^{-1}$};
  \foreach \p in {a,b,c} \fill (\p) circle (1.6pt);
  \node[left] at (a) {$1$}; \node[right] at (b) {$g$}; \node[above] at (c) {$gh$};
  \node at (1.7,-1.25) {$\psi(g)+\psi(h)-\psi(gh)$};
\end{scope}
\end{tikzpicture}
\caption{Left: a homogeneous quasimorphism assigns a number to a pair of pants. Right: an
arbitrary function assigns a number to a triangle. The dashed seams cut the pair of pants into two
hexagons; spinning the seams around the boundary turns each hexagon into an ideal triangle
(Figure~\ref{figure:spinning}).}
\label{figure:pants_triangle}
\end{figure}

A pair of pants is made of two triangles. In hyperbolic geometry this can be taken quite literally:
a hyperbolic pair of pants with geodesic boundary can be cut into two ideal triangles, by spinning
the seams around the boundary (see \cite{Thurston_notes} Chapter~8, and
Figure~\ref{figure:spinning}). The doubling inequality $D(\bar\psi) \le 2 D(\psi)$ is the group
theoretic shadow of this decomposition: a pair of pants never carries more than two triangles' worth.

\begin{figure}[htpb]
\centering
\includegraphics[width=0.92\textwidth]{figs/fig_spun_pants.pdf}
\caption{Spinning. Left: the three seams of Figure~\ref{figure:pants_triangle} are spun around the
boundary, so that each seam spirals into a boundary component at both ends. What is left is two
ideal triangles (light and dark), whose corners have been pushed off to infinity along the
boundary. Right: the same thing in the universal cover. The three red geodesics are lifts of the
boundary, with the orientations of the pants, and $\alpha_+,\beta_+,\gamma_+$ are their forward
endpoints. Sliding the corners of a hexagon forward along the red geodesics (grey dashed seams
before, teal after), the central triangle of the hexagon (dashed) converges to the ideal triangle
with vertices $\alpha_+,\beta_+,\gamma_+$ (shaded), and the thin triangles between it and the red
geodesics carry less and less area. The left picture is drawn to scale: the seams are geodesics of the
hyperbolic metric on the disc minus two discs in which the three circles are geodesics.}
\label{figure:spinning}
\end{figure}

So one is led to ask: is the factor of two always attained? That is, given a homogeneous
quasimorphism $\varphi$, is there always a function $\psi$ at bounded distance from $\varphi$ whose
defect is only half that of $\varphi$? Since a pair of pants is made of two triangles, one might
hope that a triangle can be made to carry exactly half of what a pair of pants carries. The answer
is yes.

\subsection{Statement of results}\label{subsection:statement}

For a homogeneous quasimorphism $\varphi$ on $G$ write
$$N(\varphi):=\inf \lbrace D(\psi) \; : \; \psi:G\to\R \text{ and } \sup_{g\in G}
|\psi(g)-\varphi(g)| < \infty \rbrace.$$
We will see in a moment that $N(\varphi)$ is the Gromov norm of a class in bounded cohomology.

\begin{theoremA}
Let $G$ be a group and let $\varphi$ be a homogeneous quasimorphism on $G$. Then
$$\min\left\lbrace D(\psi) \; : \; \psi:G \to \R \text{ and } \sup_{g\in G} |\psi(g)-\varphi(g)| < \infty \right\rbrace = \frac 1 2 D(\varphi).$$
The minimum is attained by a function $\psi$ which is {\em antisymmetric}; i.e.\
$\psi(g^{-1})=-\psi(g)$ for all $g$. Moreover, every $\psi$ attaining the minimum satisfies
$|\psi(g)-\varphi(g)| \le D(\varphi)/2$ for all $g\in G$.
\end{theoremA}

So $N(\varphi)=D(\varphi)/2$, and the infimum defining $N(\varphi)$ is attained.
One inequality is easy, and we dispose of it now. It uses two basic facts, proved in
\S~\ref{section:background}: a homogeneous quasimorphism is constant on conjugacy classes
(Lemma~\ref{lemma:class_function}), and any $\psi$ at bounded distance from a homogeneous $\varphi$
satisfies $|\psi-\varphi|\le D(\psi)$ (Lemma~\ref{lemma:homogenization}).

\begin{lemma}[doubling]\label{lemma:doubling}
If $\varphi$ is homogeneous and $\psi-\varphi$ is bounded then $D(\varphi) \le 2D(\psi)$.
\end{lemma}
\begin{proof}
Note that $D(\psi)$ is finite, since $\psi$ differs from the quasimorphism $\varphi$ by a
bounded function. For $x,y\in G$ and $n \ge 1$ there is an identity
$$(xy)^n = x^n \cdot (x^{-(n-1)}yx^{n-1})\cdot (x^{-(n-2)}yx^{n-2}) \cdots (x^{-1}yx)\cdot y$$
expressing $(xy)^n$ as a product of $n+1$ factors: $x^n$, and $n$ conjugates of $y$. Multiplying
the factors costs at most $nD(\psi)$ in the value of $\psi$. The value of $\psi$ on each conjugate of $y$
differs from $\varphi(y)$ by at most $D(\psi)$, by the two facts just mentioned, so replacing these values
by $\varphi(y)$ costs at most another $nD(\psi)$. Thus
$$|\psi((xy)^n)-\psi(x^n)-n\varphi(y)| \le 2nD(\psi).$$
Dividing by $n$ and letting $n \to \infty$ gives $|\varphi(xy)-\varphi(x)-\varphi(y)| \le 2D(\psi)$.
\end{proof}

The idea is that the defect of $\varphi$ at $(x,y)$ is a long-run average of the defects of
$\psi$, and that each step in the long run costs $\psi$ two defects rather than one: one for a
multiplication, and one for replacing $\psi$ by $\varphi$. (The proof in \cite{Calegari_scl}
Lemma~2.58 instead writes $x^{2n}y^{2n}(xy)^{-2n}$ as a product of $n$ commutators.) So
$N(\varphi)\ge D(\varphi)/2$, and the content of Theorem~A is the reverse inequality, together with
the fact that the infimum is attained. The last sentence of Theorem~A costs nothing, since
$|\psi-\varphi|\le D(\psi)$.

\medskip

Theorem~A can be restated in the language of bounded cohomology. The coboundary $\delta\varphi$,
defined by $\delta\varphi(g,h)=\varphi(g)+\varphi(h)-\varphi(gh)$, is a bounded $2$-cocycle, and
determines a class $[\delta\varphi]$ in the second bounded cohomology group $H^2_b(G;\R)$. The
bounded $2$-cocycles in the same class are exactly the $\delta\psi$ with $\psi-\varphi$ bounded,
so the Gromov norm of the class is $\bnorm{\varphi} = N(\varphi)$. Thus Theorem~A says
$$\bnorm{\varphi} = \frac 1 2 D(\varphi)$$
for every homogeneous quasimorphism $\varphi$ on every group, and that the norm is attained.

Here is what this means. Write $Q(G)$ for the space of homogeneous quasimorphisms on $G$, and
$H^1(G)$ for the subspace of homomorphisms to $\R$. The defect is a norm on $Q(G)/H^1(G)$, and
the map $\varphi \to [\delta\varphi]$ identifies $Q(G)/H^1(G)$ with the kernel of the comparison
map $H^2_b(G;\R) \to H^2(G;\R)$ from bounded to ordinary cohomology (\cite{Calegari_scl}
Theorem~2.50). So Theorem~A says that this identification is exactly half an isometry: on the
classes that vanish in ordinary cohomology, the Gromov norm is half the defect of the homogeneous
representative. Exact values of Gromov norms are hard to come by; famous examples are the norm of
the volume class of a closed hyperbolic manifold, which is dual to Gromov's simplicial volume
\cite{Gromov}, and the norm of the Euler class of flat bundles, computed by Bucher--Monod
\cite{Bucher_Monod}. Theorem~A computes the norm on the whole of this kernel, for every group.

\medskip

The third of our proofs of Theorem~A is constructive: the minimizer is obtained by averaging
$\varphi$ over a random ``tail''. To state this precisely we need a little terminology. A
probability measure $\mu$ on $G$ is {\em symmetric} if $\mu(g)=\mu(g^{-1})$ for all $g$. A function
$\psi$ on $G$ is {\em $\mu$-harmonic} if $\psi(g)=\sum_h \mu(h)\psi(gh)$ for every $g$; i.e.\ if the
value of $\psi$ at each point is the average of its values one random step later.

\begin{theoremB}
Let $G$ be a countable group, let $\varphi$ be a homogeneous quasimorphism on $G$, and let $\mu$ be
a symmetric probability measure on $G$ with $\mu(g)>0$ for every $g$ and with
$\sum_g \mu(g)|\varphi(g)|<\infty$. Then
\begin{enumerate}
\item{there is a unique antisymmetric $\mu$-harmonic function $\psi_\mu$ at bounded distance from
$\varphi$;}
\item{$D(\psi_\mu) \le D(\psi)$ for every $\psi$ at bounded distance from $\varphi$; and}
\item{$D(\psi_\mu)=D(\varphi)/2$.}
\end{enumerate}
Explicitly, $\psi_\mu(g)=\lim_{N \to \infty} \E\,\varphi(gXY)$, where $X$ and $Y$ are independent
products of independent $\mu$-random elements of $G$, whose numbers of factors are chosen
independently and uniformly from $\lbrace 0,1,\cdots,N-1 \rbrace$.
\end{theoremB}

So harmonic averaging is an explicit recipe for a minimizer. Part (2) holds for every bounded
perturbation and does not use Theorem~A; part (3) is a new proof of Theorem~A, at least for
countable groups (the general case follows by a compactness argument). The existence of an
antisymmetric harmonic representative is due to Burger--Monod (\cite{Burger_Monod_JEMS}; see
\cite{Calegari_notes} Theorem~2.15), the uniqueness of representatives that are harmonic on both
sides to Bj\"orklund--Hartnick \cite{Bjorklund_Hartnick}, and parts (1) and (2) are stated in
\cite{Calegari_notes} as Proposition~2.16, where they are attributed to an unpublished note of
T.\ Huber. Our proofs are self-contained.

\medskip

Theorem~A has an analogue in Riemannian geometry.

\begin{theoremC}[\cite{Calegari_notes} Proposition~2.3]
Let $M$ be a closed Riemannian manifold of negative sectional curvature, and let $\omega$ be a
closed $2$-form on $M$. Let $D_P$ be the supremum of $|\int_P \omega|$ over all maps of pairs of
pants $P$ into $M$ whose boundary components are closed geodesics, and let $\Did$ be the supremum
of $|\int_\Delta \omega|$ over all ideal geodesic triangles $\Delta$ in the universal cover of $M$.
Then $D_P = 2\Did$.
\end{theoremC}

(Integrals over ideal triangles are defined as limits; we make this precise in
\S~\ref{section:geometry}.) When $\omega=d\theta$ is exact, the function
$\varphi_\theta(g):=\int_{\gamma_g} \theta$, where $\gamma_g$ is the closed geodesic in the free
homotopy class of $g \in \pi_1(M)$, is a homogeneous quasimorphism with $D(\varphi_\theta)=D_P$,
and Theorem~C is then a geometric version of the statement that $\varphi_\theta$ admits a
representative of half the defect. The proof sketched in \cite{Calegari_notes} uses the ergodicity
of the geodesic flow. In \S~\ref{section:extension} we deduce Theorem~C for {\em every} closed
$2$-form from Theorems~A and B, applied to a central extension of $\pi_1(M)$; the random walk takes
the place of the geodesic flow. When $\omega=d\theta$, the harmonic representative of
$\varphi_\theta$ integrates $\theta$ along a segment joining two independent random points far out
towards infinity (Proposition~\ref{proposition:exact_formula} and Figure~\ref{figure:detour}).

\subsection{Three proofs}\label{subsection:three_proofs}

We give three proofs of Theorem~A. They are independent of each other, and each can be read
without the others.

\medskip

{\bf First proof: duality.} Stable commutator length (scl) measures the least complexity of a
surface whose boundary wraps around a given collection of loops. It is dual to homogeneous
quasimorphisms, and in fact it is dual in {\em two} ways. Bavard's duality theorem
\cite{Bavard} says that
$$\scl(c)=\sup_\varphi \frac {\varphi(c)} {2D(\varphi)}$$
for every chain $c$ (a formal sum of group elements, trivial in homology). The proof of Bavard's
theorem in \cite{Calegari_scl} shows along the way that
$$\scl(c)=\sup_\varphi \frac {\varphi(c)} {4N(\varphi)}.$$
The $2$ and the $4$ have the same origin: a surface of Euler characteristic $\chi$ can be cut into
$-\chi$ pairs of pants, or into (about) $-2\chi$ triangles. Thus the defect and twice $N$ are two
norms with the same dual norm. Two such norms are equal as soon as their unit balls are closed under
pointwise limits, by the Hahn--Banach theorem (Figure~\ref{figure:support}). The unit ball of the
defect is evidently closed; the unit ball of $N$ is closed by a compactness argument, because a
quasimorphism can never stray further from its homogenization than its own defect. This proof is
short, but it says nothing about what the minimizer looks like. See \S~\ref{section:duality}.

\medskip

{\bf Second proof: a surface from a counterexample.} If the theorem failed for some $\varphi$, an
infinite system of linear inequalities in the unknowns $\psi(g)$ would have no solution; by
compactness, some finite subsystem would already have no solution. A theorem of the alternative
(i.e.\ Farkas' lemma) then produces a {\em certificate}: a nonnegative integer combination of the
inequalities whose left hand side cancels identically and whose right hand side is negative. The
point is that a certificate is really a recipe for building a surface. Each inequality that
constrains $\psi$ on a triangle becomes a disk; each inequality comparing $\psi$ with $\varphi$
becomes an annulus; and the cancellation in the left hand side tells us how to glue these pieces
together with bands. Counting Euler characteristic shows that the surface violates the inequality
$\varphi(\partial S) \le -\chi(S)D(\varphi)$, which one proves by cutting the surface into
pants. What makes the numbers come out right is that each triangle and each annulus contributes
exactly $1/2$ to $-\chi(S)$; this is where the factor of $1/2$ in Theorem~A comes from. The surface
proof is what the duality proof becomes when the functional analysis is unwound into finite
dimensional linear algebra. See \S~\ref{section:proof_I}.

\medskip

{\bf Third proof: averaging along random walks.} Here a minimizer is constructed explicitly, as the
harmonic representative $\psi_\mu$ of Theorem~B. To bound its defect, take two copies of the
triangle with vertices $1$, $g$, $gh$, and join their corners by three long independent random
paths. The result is a pair of pants (Figure~\ref{figure:closing}), so the value of $\varphi$ on
its boundary is at most $D(\varphi)$ in absolute value, whatever paths were chosen. The point is
that as the paths get longer, the expected value of $\varphi$ on each boundary component converges
to the sum of the values of $\psi_\mu$ on the two triangle edges it runs along: the random paths
``wash out''. This happens because a bounded function of a long random walk cannot detect a single
letter inserted at a random place, which is a form of the law of large numbers. Summing over the
three boundary components, each triangle contributes $\psi_\mu(g)+\psi_\mu(h)-\psi_\mu(gh)$, so
twice this quantity is at most $D(\varphi)$. A second application of the same idea shows that
$\psi_\mu$ minimizes the defect, by averaging an arbitrary competitor over random triangles. See
\S~\ref{section:proof_II}.

\medskip

{\bf Geometry.} The random walk proof is a close analogue of the proof of Theorem~C sketched in
\cite{Calegari_notes}. There, one chooses an ideal triangle $\Delta$ nearly realizing $\Did$, takes
two copies of it, and joins their corners by three long geodesic arcs whose directions at their
endpoints are prescribed; the ergodicity of the geodesic flow guarantees that such arcs exist.
Straightening the boundary of the resulting pair of pants changes the integral of $\omega$ by a
small amount, and one obtains a pair of pants with geodesic boundary whose integral is nearly
$2\Did$. In \S~\ref{section:geometry} we give this argument, and in \S~\ref{section:extension}
we give a second proof of Theorem~C which uses Theorems~A and B in place of the geodesic flow. In
\S~\ref{section:dictionary} we compare the two closing arguments in a dictionary, and explain why
the surface proof needs no ergodic theory at all.

\subsection{Context}\label{subsection:context}

{\bf Bounded cohomology and quasimorphisms.} Bounded cohomology was introduced by Gromov
\cite{Gromov}, in connection with simplicial volume, and its foundations were developed by Ivanov
\cite{Ivanov_foundations,Ivanov_notes}. Matsumoto--Morita \cite{Matsumoto_Morita} and Ivanov
\cite{Ivanov_second} showed that the Gromov seminorm on $H^2_b$ is a norm, so that $H^2_b(G;\R)$
is a Banach space. Frigerio's book \cite{Frigerio} is a modern account, and Monod
\cite{Monod_book,Monod_ICM} develops the theory for locally compact groups. Brooks
\cite{Brooks} constructed counting quasimorphisms on free groups, which show that $H^2_b$ of a
free group is infinite dimensional (see also Mitsumatsu \cite{Mitsumatsu} for surface groups, and
Grigorchuk's survey \cite{Grigorchuk}); Epstein--Fujiwara \cite{Epstein_Fujiwara}, Fujiwara
\cite{Fujiwara} and Bestvina--Fujiwara \cite{Bestvina_Fujiwara} extended these constructions to
hyperbolic groups, groups acting on hyperbolic spaces, and mapping class groups. Barge--Ghys
\cite{Barge_Ghys_surfaces} studied the bounded cohomology of hyperbolic surface and manifold groups
by integrating differential forms along geodesics and over geodesic triangles, which is the
construction underlying Theorem~C. The rotation number \cite{Poincare} and the bounded Euler class
are the classical examples; the bounded Euler class determines a circle action up to
semiconjugacy \cite{Ghys_semiconjugacy,Matsumoto_numerical,Bucher_Frigerio_Hartnick}, and Ghys'
survey \cite{Ghys_circle} explains all of this. For a short introduction to quasimorphisms see
Kotschick \cite{Kotschick}.

\medskip

{\bf Stable commutator length.} Bavard \cite{Bavard} proved the duality between stable commutator
length and homogeneous quasimorphisms. The monograph \cite{Calegari_scl} develops the theory of
scl, including generalized Bavard duality for chains (\cite{Calegari_scl} Theorem~2.79), which
we use in \S~\ref{section:duality}; see also \cite{Calegari_faces}.

\medskip

{\bf The question and what was known.} The question answered by Theorem~A goes back to Marc Burger
and the author. It appears in print as a conjecture in Rolli's paper \cite{Rolli_free} (in the
remark after Proposition~3.8), as Question~2.14 of the notes \cite{Calegari_notes}, and as
Problem~18.24 of the Kourovka Notebook \cite{Kourovka}, where it is posed for free groups; it first
appeared there in the 18th issue (2014), and is listed as open in the 21st issue (2026). Rolli
\cite{Rolli_split} also describes it as an open question. (For countable groups, posing the question
for free groups loses nothing. A surjection $\pi:F\to G$ pulls a homogeneous quasimorphism on $G$
back to one on $F$ with the same defect, and if $F$ and $G$ are countable, $\pi$ induces an
isometric embedding $H^2_b(G;\R)\to H^2_b(F;\R)$ (\cite{Rolli_split} Theorem~3, citing
\cite{Huber} Theorem~2.14); so $N$ is unchanged too.) The lower bound
$N(\varphi)\ge D(\varphi)/2$ is Bavard's (Lemma~\ref{lemma:doubling}), and all of the
ingredients of the duality proof in \S~\ref{section:duality} are already in my monograph
\cite{Calegari_scl}, but the conclusion is not drawn there. Several special cases were known:
\begin{itemize}
\item{rotation quasimorphisms associated to actions on the circle, by the Milnor--Wood
inequality and a compressibility argument (\cite{Calegari_scl} Remark~4.69 and
Proposition~4.70);}
\item{a counting quasimorphism on a free group (Bavard \cite{Bavard} \S~3.8, as reported by
Rolli \cite{Rolli_split});}
\item{the quasimorphisms on free groups constructed by Rolli \cite{Rolli_free}, for which
homogenization exactly doubles the defect (\cite{Rolli_free} Proposition~3.6);}
\item{split quasimorphisms on free products (\cite{Rolli_split} Theorem~14); and}
\item{the de Rham analogue in negative curvature, Theorem~C (\cite{Calegari_notes}
Proposition~2.3).}
\end{itemize}

{\bf Harmonic representatives and random walks.} Burger--Monod \cite{Burger_Monod_JEMS,
Burger_Monod_GAFA} used harmonic representatives of bounded classes, and the minimizing property
in Theorem~B is attributed in \cite{Calegari_notes} to Huber. Bj\"orklund--Hartnick
\cite{Bjorklund_Hartnick} showed that every quasimorphism is at bounded distance from one which is
(quasi-)harmonic on both sides, and that this representative is unique up to an additive constant,
by an argument of U.\ Bader using the double ergodicity of the Poisson boundary (Kaimanovich
\cite{Kaimanovich_double}); they used it to prove limit theorems for quasimorphisms along random
walks. The representative in the third proof is of this kind, and
Corollary~\ref{corollary:unique} below is the same uniqueness statement, with a direct proof.
Bounded harmonic functions and boundaries of random walks are discussed by Kaimanovich--Vershik
\cite{Kaimanovich_Vershik}. Quasimorphisms along random paths are also studied in
\cite{Calegari_Fujiwara,Calegari_Maher}.

\medskip

{\bf Straightening and negative curvature.} Straightening of simplices goes back to Thurston
\cite{Thurston_notes} and Gromov \cite{Gromov}; see Inoue--Yano \cite{Inoue_Yano} for variable
negative curvature and Mineyev \cite{Mineyev} for hyperbolic groups. Spinning a triangulation
around closed geodesics to obtain ideal triangles is explained in \cite{Thurston_notes}
Chapter~8. For the ergodicity of the geodesic flow in negative curvature see Anosov
\cite{Anosov} and Brin's appendix to Ballmann's book \cite{Ballmann}. Central extensions and their
bounded Euler classes are discussed in \cite{Barge_Ghys_Euler,Gersten,Neumann_Reeves,
Frigerio_Sisto,Eisenbud_Hirsch_Neumann}.

\subsection{Origin and credit}\label{subsection:credit}

The question answered by Theorem~A was formulated by Marc Burger and me, following discussions in
2007; it appeared in print as a conjecture in \cite{Rolli_free} (2009). The second and third proofs
of Theorem~A and the proof of Theorem~B in \S\S~\ref{section:proof_I}--\ref{section:proof_II}, the
proof of Theorem~C by a central extension in \S~\ref{section:extension}, and the dictionary of
\S~\ref{section:dictionary} were found by Astra (ChatGPT, an AI model made by OpenAI), working for
me in December 2026, and were written up by Astra in a preprint on which the present paper is
based. The observation that Theorem~A also follows from the two forms of Bavard duality
(\S~\ref{section:duality}) was made by Claude, an AI model made by Anthropic, during an independent
check of Astra's proofs; the arguments of \cite{Calegari_scl} on which it relies were checked
independently as well. When I wrote the monograph \cite{Calegari_scl} I already noticed the equality of norms
$\scl(c)=\sup_\varphi \varphi(c)/2D(\varphi)=\sup_\varphi \varphi(c)/4N(\varphi)$, but interpreted this as a
proof of Theorem~A only for extremal $\varphi$ (those achieving equality for some $c$), without
taking the elementary extra step of applying the Hahn--Banach theorem. More interesting than the
statement of Theorem~A itself are the constructive proofs given in this note, and their connection
to geometry and ergodic theory. The present exposition was prepared with Claude, working in conversation
with me; Claude also supplied the details of a few steps (for instance
Lemma~\ref{lemma:ideal_triangles} and Remark~\ref{remark:extremal}) and made the figures, several of
them adapted from Astra's preprint. I consider Astra and Claude to deserve credit as coauthors of
this paper; only the rules of the site on which it is posted bar me from formalizing this in the
author byline.

\section{Background}\label{section:background}

Throughout this section $G$ is a group, $\varphi$ is a homogeneous quasimorphism on $G$, and $\psi$
denotes an arbitrary function $G \to \R$.

\subsection{Homogenization}

Here are the basic facts about homogenization that we use. They are all standard (see e.g.\
\cite{Calegari_scl} \S~2.2), but the proofs are short, so we give them.

\begin{lemma}[homogenization]\label{lemma:homogenization}
Let $\psi$ be a quasimorphism.
\begin{enumerate}
\item{For every $g \in G$ and $n\ge 1$ we have $|\psi(g^n)-n\psi(g)| \le (n-1)D(\psi)$.}
\item{The limit $\bar{\psi}(g):=\lim_{n \to \infty} \psi(g^n)/n$ exists for every $g$, the function
$\bar{\psi}$ is homogeneous, and $|\psi(g)-\bar{\psi}(g)| \le D(\psi)$ for all $g$.}
\item{If $\varphi$ is homogeneous and $\psi-\varphi$ is bounded, then $\varphi=\bar{\psi}$, and
therefore $|\psi-\varphi| \le D(\psi)$.}
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) follows by induction, since multiplying $n$ copies of $g$ takes $n-1$
multiplications, each of which introduces an error of at most $D(\psi)$. The sequence
$a_n:=\psi(g^n)+D(\psi)$ is subadditive, so $a_n/n$ converges to $\inf a_n/n$ by Fekete's lemma,
and this infimum is finite by (1). Dividing (1) by $n$ and taking the limit gives
$|\bar{\psi}(g)-\psi(g)|\le D(\psi)$. Evidently $\bar{\psi}(g^k)=k\bar{\psi}(g)$ for $k\ge 0$, and
$\bar{\psi}(g^{-1})=-\bar{\psi}(g)$ because $|\psi(g^n)+\psi(g^{-n})-\psi(1)| \le D(\psi)$. For
(3), if $|\psi-\varphi|\le C$ then $|\psi(g^n)/n - \varphi(g)| \le C/n \to 0$.
\end{proof}

In other words, a quasimorphism never strays further from its homogenization than its own defect.
This simple fact will be important for us, because it gives compactness: the functions $\psi$ at
bounded distance from $\varphi$ with $D(\psi)\le d$ all lie in the product of the intervals
$[\varphi(g)-d,\varphi(g)+d]$, which is compact by Tychonoff's theorem.

\begin{lemma}[class function]\label{lemma:class_function}
A homogeneous quasimorphism $\varphi$ satisfies $\varphi(g^{-1})=-\varphi(g)$ and
$\varphi(hgh^{-1})=\varphi(g)$ for all $g,h$. Consequently $\varphi(gh)=\varphi(hg)$, and
$\varphi$ vanishes on elements of finite order.
\end{lemma}
\begin{proof}
The first identity is homogeneity with $n=-1$. Two applications of the defect inequality give
$|\varphi(hg^nh^{-1})-\varphi(h)-\varphi(g^n)-\varphi(h^{-1})| \le 2D(\varphi)$; since
$\varphi(h^{-1})=-\varphi(h)$ and $hg^nh^{-1}=(hgh^{-1})^n$, homogeneity gives
$|n\varphi(hgh^{-1})-n\varphi(g)| \le 2D(\varphi)$ for all $n$. The element $gh$ is conjugate to
$hg$, and if $g^n=1$ then $n\varphi(g)=\varphi(1)=0$.
\end{proof}

We will use the identity $\varphi(gh)=\varphi(hg)$ constantly, to move letters cyclically from one
end of a product to the other inside $\varphi$.

\begin{lemma}[antisymmetrization]\label{lemma:antisymmetrization}
For any $\psi$ let $\psi^-(g):=\frac 1 2(\psi(g)-\psi(g^{-1}))$. Then $D(\psi^-)\le D(\psi)$, and if
$\psi-\varphi$ is bounded so is $\psi^--\varphi$.
\end{lemma}
\begin{proof}
One checks that $\delta\psi^-(g,h) = \frac 1 2 (\delta\psi(g,h)-\delta\psi(h^{-1},g^{-1}))$, where
$\delta\psi(g,h):=\psi(g)+\psi(h)-\psi(gh)$. The second claim holds because $\varphi$ is
antisymmetric.
\end{proof}

\subsection{Bounded cohomology}

Recall that $Q(G)$ is the real vector space of homogeneous quasimorphisms on $G$, that $H^1(G)$ is
the subspace of homomorphisms $G \to \R$, and that $N(\varphi)$ is the infimum of $D(\psi)$ over all
$\psi$ at bounded distance from $\varphi$; it is the Gromov norm of the class $[\delta\varphi]$ in
$H^2_b(G;\R)$. Both $D(\varphi)$ and $N(\varphi)$ are unchanged if we add a homomorphism to
$\varphi$, and both are seminorms on $Q(G)$; the defect vanishes exactly on $H^1(G)$. By
Lemma~\ref{lemma:doubling}, and because $\psi=\varphi$ is a candidate,
\begin{equation}\label{equation:sandwich}
\frac 1 2 D(\varphi) \le N(\varphi) \le D(\varphi).
\end{equation}
Theorem~A says that the left hand inequality is always an equality.

\subsection{Surfaces and stable commutator length}\label{subsection:scl}

Let $X$ be a connected space with $\pi_1(X)=G$. An oriented loop in $X$ determines a conjugacy
class in $G$, so by Lemma~\ref{lemma:class_function} a homogeneous quasimorphism can be evaluated
on oriented loops. Here is the basic inequality relating quasimorphisms and surfaces.

\begin{lemma}[pants inequality]\label{lemma:pants_inequality}
Let $S$ be a compact oriented surface, every component of which has Euler characteristic
$\le 0$, and let $f:S \to X$ be a map. Then
$$\Bigl|\sum_{C \subset \partial S} \varphi(f(C))\Bigr| \le -\chi(S)\,D(\varphi),$$
where the sum is over the boundary components $C$ of $S$, with their boundary orientations.
\end{lemma}
\begin{proof}
It suffices to treat a connected $S$. If $S$ is closed there is nothing to prove, and if $S$ is an
annulus the two boundary components represent inverse conjugacy classes, so the sum is $0$.
Otherwise $S$ has negative Euler characteristic and nonempty boundary, and can be cut along
disjoint simple closed curves into $-\chi(S)$ pairs of pants. For a pair of pants, one can choose
paths from a base point to the three boundary components so that they represent elements
$a,b,c$ with $abc=1$. Then
$$\varphi(a)+\varphi(b)+\varphi(c)=\varphi(a)+\varphi(b)-\varphi(ab) \in [-D(\varphi),D(\varphi)].$$
Summing over the pants, each cutting curve appears twice with opposite orientations, and its two
contributions cancel.
\end{proof}

So $\varphi$ puts at most $D(\varphi)$ on each pair of pants, and a surface is made of
$-\chi(S)$ pairs of pants, glued along curves on which the contributions cancel
(Figure~\ref{figure:cut_pants}).

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
  \fill[teal!22] (0,0) ellipse (3.5 and 1.95);
  \fill[teal!8] (-1.2,0) ellipse (1.45 and 0.95);
  \foreach \c in {-1.9,-0.5,1.75}{\fill[white] (\c,0) circle (0.42);}
  \draw[cuff] (0,0) ++(-50:3.5 and 1.95) arc[start angle=-50,end angle=310,x radius=3.5,y radius=1.95];
  \foreach \c in {-1.9,-0.5,1.75}{\draw[cuff] (\c,0) ++(120:0.42) arc[start angle=120,end angle=-240,radius=0.42];}
  \draw[dashed,teal!70!black] (-1.2,0) ellipse (1.45 and 0.95);
  \node at (-1.9,0) {$a$};
  \node at (-0.5,0) {$b$};
  \node at (1.75,0) {$c$};
  \node[red!65!black] at (3.05,1.55) {$d$};
  \node[teal!70!black] at (-2.35,0.95) {$\gamma$};
  \node at (-1.2,0.6) {$P_1$};
  \node at (0.6,-1.35) {$P_2$};
\end{tikzpicture}
\caption{A sphere with four holes, cut along the dashed curve $\gamma$ into two pairs of pants
$P_1$ and $P_2$. Each pair of pants contributes at most $D(\varphi)$ in absolute value. The curve
$\gamma$ is a boundary component of both, with opposite orientations, so its contributions
$\varphi(\gamma)$ and $\varphi(\gamma^{-1})=-\varphi(\gamma)$ cancel, and
$|\varphi(a)+\varphi(b)+\varphi(c)+\varphi(d)|\le 2D(\varphi)$.}
\label{figure:cut_pants}
\end{figure}

A {\em real chain} is a finite formal sum $c=\sum_i t_i g_i$ with $t_i \in \R$ and $g_i \in G$, and
it is {\em null-homologous} if $\sum_i t_i [g_i]=0$ in $H_1(G;\R)$. Let $B_1^H(G)$ denote the
real vector space of null-homologous real chains, modulo the subspace spanned by all chains of the
form $g^n-ng$ and $g-hgh^{-1}$ (\cite{Calegari_scl} Definition~2.78). Note that $g^{-1}=-g$ in
$B_1^H(G)$. A homogeneous quasimorphism extends linearly to chains, and by
Lemma~\ref{lemma:class_function} it descends to a linear function on $B_1^H(G)$; homomorphisms
vanish on null-homologous chains. Hence there is a pairing
$$\langle \varphi,c \rangle := \varphi(c) = \sum_i t_i\varphi(g_i)$$
between $Q(G)/H^1(G)$ and $B_1^H(G)$.

For an integral chain $c = \sum_i g_i$ (the $g_i$ need not be distinct), represented by loops
$\gamma_i$ in $X$, an {\em admissible surface} is a compact oriented surface $S$, each component of
which has Euler characteristic $\le 0$, together with a map $f:S \to X$ whose restriction to
$\partial S$ factors through a covering map $\partial S \to \coprod_i S^1$ of some positive degree
$n(S)$ on each circle, followed by $\coprod \gamma_i$. The {\em stable commutator length} is
$$\scl(c):=\inf_S \frac {-\chi(S)} {2n(S)}$$
over all admissible surfaces. It is homogeneous under multiplying $c$ by positive integers,
and extends uniquely to a seminorm on $B_1^H(G)$; see \cite{Calegari_scl} \S~2.6 for details.
If $S$ is admissible for $c$ then Lemma~\ref{lemma:pants_inequality} gives
$n(S)\varphi(c) \le -\chi(S)D(\varphi)$, so that
\begin{equation}\label{equation:easy_Bavard}
\varphi(c) \le 2D(\varphi)\,\scl(c) \quad \text{for all } c \in B_1^H(G).
\end{equation}
Bavard's duality theorem says that this inequality is sharp:

\begin{theorem}[generalized Bavard duality; \cite{Bavard}, \cite{Calegari_scl} Theorem~2.79]\label{theorem:Bavard}
For every $c \in B_1^H(G)$,
$$\scl(c)=\sup_{\varphi} \frac {\varphi(c)} {2D(\varphi)},$$
where the supremum is over $\varphi\in Q(G)$ that are not homomorphisms.
\end{theorem}

\section{First proof: duality}\label{section:duality}

In this section we prove Theorem~A by comparing two dual descriptions of stable commutator length.
Consider the two convex subsets of $Q(G)$
$$K_D:=\lbrace \varphi \in Q(G) : D(\varphi) \le 1/2 \rbrace, \qquad
K_N:=\lbrace \varphi \in Q(G) : N(\varphi) \le 1/4 \rbrace.$$
(The normalization is chosen so that both have support function exactly $\scl$, as we will see.)
Both contain the subspace $H^1(G)$ of homomorphisms, and both are unchanged by adding a
homomorphism. By (\ref{equation:sandwich}) we have $K_N \subset K_D$, and Theorem~A says exactly
that $K_N=K_D$.

\subsection{The idea}

For a convex set $K\subset Q(G)$, the function $c \to \sup_{\varphi \in K} \varphi(c)$ on
$B_1^H(G)$ is its {\em support function}; it records how far $K$ extends in each ``direction'' $c$.
Here is the key fact. We postpone its proof to \S~\ref{subsection:two_dualities}.

\begin{proposition}[two forms of duality]\label{proposition:two_dualities}
For every $c \in B_1^H(G)$,
$$\sup_{\varphi \in K_D} \varphi(c) \;\le\; \scl(c) \;\le\; \sup_{\varphi \in K_N} \varphi(c).$$
Since $K_N \subset K_D$, both inequalities are equalities.
\end{proposition}

The left inequality is (\ref{equation:easy_Bavard}), the easy half of Bavard duality, which comes
from cutting surfaces into pants. The right inequality is the real content, and it is what the
proof of Bavard's theorem in \cite{Calegari_scl} actually establishes, before
Lemma~\ref{lemma:doubling} is used to pass to Theorem~\ref{theorem:Bavard}.

So $K_D$ and $K_N$ have the same support function, namely $\scl$. A closed convex set is the
intersection of the half-spaces that contain it, so it is determined by its support function. Thus
if $K_N$ is closed, it cannot be strictly smaller than $K_D$ (Figure~\ref{figure:support}). We show
that $K_N$ is closed in \S~\ref{subsection:compactness}, and put the pieces together in
\S~\ref{subsection:proof_A}.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm]
  \fill[teal!8,draw=teal!70!black,thick] (-2,-1.2)--(2,-1.2)--(2.3,0.6)--(0,1.8)--(-2.3,0.6)--cycle;
  \fill[red!8,draw=red!65!black,thick] (0,0) ellipse (1.9 and 1.05);
  \node[teal!70!black] at (-1.65,1.25) {$K_D$};
  \node[red!65!black] at (-0.4,0) {$K_N$};
  \coordinate (t) at (1.863,0.207);
  \coordinate (d) at (-0.342,0.9397);
  \draw[dashed,red!65!black] ($(t)-1.6*(d)$)--($(t)+1.7*(d)$);
  \coordinate (p) at (2.05,0.55);
  \draw[dashed,teal!70!black] ($(p)-1.9*(d)$)--($(p)+1.3*(d)$);
  \fill (p) circle (1.7pt) node[above right] {$\varphi$};
  \draw[-{Stealth[length=2.6mm]},thick] ($(t)-1.25*(d)$)--++(0.85,0.31) node[right] {$c$};
\end{tikzpicture}
\caption{If a closed convex set $K_N$ is contained in a convex set $K_D$, and there is a point
$\varphi$ in $K_D$ but not in $K_N$, then some linear function $c$ is bigger at $\varphi$ than
anywhere on $K_N$. The red dashed line is the support line of $K_N$ in the direction $c$ (the level
set of $c$ beyond which there is no more of $K_N$), and the teal dashed line is the level set of
$c$ through $\varphi$. So $K_D$ sticks out further than $K_N$ in the direction $c$, and the two
sets have different support functions.}
\label{figure:support}
\end{figure}

\subsection{Compactness}\label{subsection:compactness}

We give $Q(G)$ the topology of pointwise convergence; i.e.\ we think of it as a subset of the
product $\R^G$.

\begin{lemma}[compactness]\label{lemma:compactness}
\mbox{}
\begin{enumerate}
\item{For every $\varphi \in Q(G)$ the infimum defining $N(\varphi)$ is attained, and every
$\psi$ attaining it satisfies $|\psi-\varphi| \le N(\varphi)$.}
\item{The set $K_N$ is convex, and closed in $\R^G$.}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $N=N(\varphi)$. For each $n \ge 1$ let $C_n$ be the set of $b$ in the product
$\prod_{g\in G}[-N-1,N+1]$ for which $D(\varphi+b) \le N+1/n$. This set is nonempty: there is some
$\psi$ with $\psi-\varphi$ bounded and $D(\psi)\le N+1/n$, and then $b=\psi-\varphi$ satisfies
$|b|\le D(\psi) \le N+1$ by Lemma~\ref{lemma:homogenization}. The product is compact by
Tychonoff's theorem, and $C_n$ is closed in it, since the inequality $D(\varphi+b)\le N+1/n$ is an
intersection of conditions, each involving only three coordinates. The $C_n$ are nested, so their
intersection contains some $b$, and then $\psi=\varphi+b$ satisfies $D(\psi)=N$. By
Lemma~\ref{lemma:homogenization} again, $|\psi-\varphi|\le N$. This proves (1).

Convexity of $K_N$ holds because $N$ is a seminorm. For closedness, let $\mathcal{B}:=[-1/4,1/4]^G$,
which is compact, and let $\mathcal{F}$ be the set of pairs $(\varphi,b) \in \R^G \times \mathcal{B}$
for which $\varphi$ is homogeneous and $D(\varphi+b) \le 1/4$. Each of these conditions involves
finitely many coordinates at a time, so $\mathcal{F}$ is closed. If $(\varphi,b) \in \mathcal{F}$
then $\varphi$ is a quasimorphism (with $D(\varphi)\le 1$) and $N(\varphi)\le 1/4$; conversely, if
$\varphi \in K_N$ then by (1) there is a $\psi$ with $D(\psi)\le 1/4$ and $|\psi-\varphi|\le 1/4$,
so that $(\varphi,\psi-\varphi) \in \mathcal{F}$. Thus $K_N$ is the image of $\mathcal{F}$ under
the projection $\R^G \times \mathcal{B} \to \R^G$. Since $\mathcal{B}$ is compact, this projection
takes closed sets to closed sets (the ``tube lemma''), so $K_N$ is closed.
\end{proof}

The compactness comes entirely from Lemma~\ref{lemma:homogenization}: a function at bounded
distance from $\varphi$ with small defect is {\em uniformly} close to $\varphi$, with a bound
depending only on its defect.

\subsection{Proof of Theorem A}\label{subsection:proof_A}

\begin{proof}[Proof of Theorem~A]
If $D(\varphi)=0$ then $\varphi$ is a homomorphism and there is nothing to prove, so after scaling
we may assume $D(\varphi)=1/2$; i.e.\ that $\varphi \in K_D$. Suppose for a contradiction that
$\varphi \notin K_N$. By Lemma~\ref{lemma:compactness}, $K_N$ is a closed convex subset of $\R^G$.
The space $\R^G$, with the topology of pointwise convergence, is a locally convex topological vector
space, so the Hahn--Banach separation theorem holds in it; and its continuous linear functionals are
the finite linear combinations of evaluations at points, i.e.\ the functionals
$\varphi \to \varphi(c)$ for finite real chains $c$. So there is a finite real chain $c$ with
$$\varphi(c) > \sup_{\varphi' \in K_N} \varphi'(c).$$
The right hand side is finite, and $K_N$ is invariant under adding homomorphisms, so $h(c)=0$ for
every homomorphism $h:G\to \R$. Since the homomorphisms to $\R$ separate points of $H_1(G;\R)$,
the chain $c$ is null-homologous, and we may think of it as an element of $B_1^H(G)$. By
Proposition~\ref{proposition:two_dualities}, the right hand side is at least $\scl(c)$, whereas
$\varphi(c)\le 2D(\varphi)\scl(c) = \scl(c)$ by (\ref{equation:easy_Bavard}). This is a
contradiction. Hence $N(\varphi) \le 1/4 = D(\varphi)/2$, and therefore $N(\varphi)=D(\varphi)/2$
by Lemma~\ref{lemma:doubling}.

By Lemma~\ref{lemma:compactness}~(1) there is a minimizer $\psi$, and it satisfies
$|\psi-\varphi|\le D(\varphi)/2$. By Lemma~\ref{lemma:antisymmetrization} its antisymmetrization
$\psi^-$ is also a minimizer.
\end{proof}

Notice how little of the structure of $\varphi$ was used: the whole argument takes place in the
space of all homogeneous quasimorphisms at once. Its inputs are the identification of $2$-chains
with surfaces (in the right inequality of Proposition~\ref{proposition:two_dualities}), the pants
inequality (in the left inequality), and the compactness coming from
Lemma~\ref{lemma:homogenization}. The doubling inequality is used only to see that the
minimum is not smaller than $D(\varphi)/2$.

\begin{remark}[extremality is not needed]\label{remark:extremal}
A homogeneous quasimorphism $\varphi$ is {\em extremal} for a chain $c$ with $\scl(c)>0$ if
$\varphi(c)=2D(\varphi)\scl(c)$; i.e.\ if it realizes the supremum in Bavard duality. One might
try to prove Theorem~A one chain at a time. For each $c$, Proposition~\ref{proposition:two_dualities}
says that the quasimorphisms that nearly realize $\scl(c)$ can be chosen to have $N$ nearly equal
to $D/2$, and with a little compactness one gets an extremal $\varphi'$ for $c$ with
$N(\varphi')=D(\varphi')/2$. To reach a {\em given} $\varphi$ in this way, $\varphi$ would have to
be the unique extremal quasimorphism for some chain (up to scaling and adding homomorphisms). But
even the weaker property, that every $\varphi$ is extremal for some chain, fails in general.

Here is why, for a free group $F$ of rank $2$. By Theorem~\ref{theorem:Bavard}, $Q(F)/H^1(F)$ with
the norm $2D$ is the dual of $B_1^H(F)$ with the (semi)norm $\scl$. (A linear function on
$B_1^H(F)$ bounded by $C\scl$ extends to a homogeneous quasimorphism, whose defect is at most $C/2$
because the chain $g+h-gh$ bounds a pair of pants and therefore has $\scl \le 1/2$.) So
$Q(F)/H^1(F)$ is also the dual of the completion $\widehat{B}$ of $B_1^H(F)$, which is a Banach
space. Since $B_1^H(F)$ has countable dimension, $\widehat{B}$ is separable, whereas
$Q(F)/H^1(F)$ is not (\cite{Calegari_scl} Example~2.62). So $\widehat{B}$ is not reflexive. A
theorem of James \cite{James} says that a separable Banach space on which every continuous linear
functional attains its norm on the unit ball is reflexive. So some $\varphi$ does not attain its
norm on the unit ball of $\widehat{B}$, and then a fortiori it does not attain it on the dense
subset given by the unit ball of $B_1^H(F)$: this $\varphi$ is extremal for no chain.

In the proof of Theorem~A, convexity and closedness of $K_N$ do the work that extremality cannot:
instead of a chain chosen in advance to suit $\varphi$, the argument uses a chain that separates
$\varphi$ from $K_N$.
\end{remark}

\subsection{Two dual descriptions of scl}\label{subsection:two_dualities}

We now prove the right inequality of Proposition~\ref{proposition:two_dualities}. It suffices to
prove it for integral chains. Indeed, both sides are homogeneous under positive scaling, so it
suffices to treat chains with rational coefficients. And on the image in $B_1^H(G)$ of the chains
supported on any finite subset of $G$, a finite dimensional space in which the rational chains are
dense, both sides are finite convex functions, hence continuous: $\scl$ is a seminorm, and the
supremum over $K_N$ is at most $\scl(c)$, by the left inequality and $K_N\subset K_D$. The argument has
two steps.

The first step is linear algebra. Let $C_1$ and $C_2$ be the real vector spaces with bases $G$ and
$G\times G$: so $C_2$ consists of formal sums of pairs $(g,h)$, and we set
$\partial(g,h):=g+h-gh$. Let $B_1:=\partial C_2$; these are exactly the null-homologous chains.
The {\em Gersten filling norm} of $a \in B_1$ is
$$\norm{a}_B:=\inf\lbrace \norm{A}_1 \; : \; \partial A = a \rbrace,$$
where $\norm{A}_1$ is the sum of the absolute values of the coefficients of $A$
(\cite{Calegari_scl} Definition~2.53). A linear function on $B_1$ extends to a linear function on
$C_1$, i.e.\ to a function $\psi$ on $G$, and the extension satisfies $|\psi(a)| \le C\norm{a}_B$
for all $a\in B_1$ exactly when $|\delta\psi(g,h)|=|\psi(\partial(g,h))| \le C$ for all $g,h$.
So the dual of $(B_1,\norm{\cdot}_B)$ is the space of {\em all} quasimorphisms, homogeneous or
not, modulo homomorphisms, with the defect as its norm (\cite{Calegari_scl} Lemma~2.56). The
Hahn--Banach theorem therefore gives
$$\norm{a}_B = \sup_\psi \frac {\psi(a)} {D(\psi)}$$
for every $a \in B_1$, where the supremum is over all quasimorphisms $\psi$ that are not
homomorphisms. This is \cite{Calegari_scl} Corollary~2.66; it is stated there for single elements
$a \in [G,G]$, but the same proof applies to every chain in $B_1$.

The second step is topology: a $2$-chain is a surface. If $c=\sum_i g_i$ is a null-homologous
integral chain, then so is $c_n:=\sum_i g_i^n$, and
$$\lim_{n \to \infty} \norm{c_n}_B/n = 4\scl(c)$$
(\cite{Calegari_scl} Lemma~2.77, and Lemma~2.69 for a single element). The idea is this. A term
$(g,h)$ of a $2$-chain is a triangle whose corners lie at the base point and whose sides are the
based loops $g$, $h$ and $(gh)^{-1}$. Triangles can be glued along sides that cancel in the
boundary, and what results is a surface whose boundary is made of the remaining sides
(Figure~\ref{figure:chain_surface}). So an integral $2$-chain whose boundary is $c_n$ can be glued
up, triangle by triangle, into a surface whose boundary wraps $n$ times around $c$; conversely, an
admissible surface of Euler characteristic $\chi$, whose boundary wraps $n$ times around $c$, can
be triangulated with about $-2\chi$ triangles; and $-2\chi/n = 4 \cdot (-\chi/2n)$. Only the
passage from $2$-chains to surfaces is needed for the inequality we want.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\begin{scope}
  \coordinate (A) at (0,0); \coordinate (B) at (2.6,-0.25); \coordinate (C) at (2.9,2.1); \coordinate (D) at (0.3,2.35);
  \fill[teal!8] (A)--(B)--(C)--cycle;
  \fill[teal!16] (A)--(C)--(D)--cycle;
  \draw[cuff] (A)--(B) node[midway,below=2pt] {$g$};
  \draw[cuff] (B)--(C) node[midway,right=2pt] {$h$};
  \draw[cuff] (C)--(D) node[midway,above=2pt] {$k$};
  \draw[cuff] (D)--(A) node[midway,left=2pt] {$(ghk)^{-1}$};
  \draw[edge,dashed] (A)--(C) node[pos=.62,below right=-1pt] {$gh$};
  \foreach \p in {A,B,C,D} \fill (\p) circle (1.5pt);
  \node[below left] at (A) {$1$}; \node[below right] at (B) {$g$};
  \node[above right] at (C) {$gh$}; \node[above left] at (D) {$ghk$};
\end{scope}
\begin{scope}[shift={(6.3,0.15)}]
  \foreach \i/\a in {0/234,1/306,2/18,3/90,4/162}{\coordinate (P\i) at (\a:1.3);}
  \fill[teal!8] (P0)--(P1)--(P2)--cycle;
  \fill[teal!16] (P0)--(P2)--(P3)--cycle;
  \fill[teal!8] (P0)--(P3)--(P4)--cycle;
  \draw[edge] (P0)--(P1) node[midway,below=2pt] {$a$};
  \draw[edge] (P1)--(P2) node[midway,right=2pt] {$b$};
  \draw[edge] (P2)--(P3) node[midway,above right=0pt] {$a^{-1}$};
  \draw[edge] (P3)--(P4) node[midway,above left=0pt] {$b^{-1}$};
  \draw[cuff] (P0)--(P4) node[midway,left=2pt] {$g^n$};
  \draw[dashed,teal!70!black] (P0)--(P2) (P0)--(P3);
  \foreach \i in {0,...,4} \fill (P\i) circle (1.5pt);
\end{scope}
\draw[-{Stealth[length=2.4mm]},thick] (8.0,1.0)--(8.9,1.0);
\begin{scope}[shift={(10.6,0.95)}]
  \draw[thick] (0,0) ellipse (1.5 and 0.85);
  \draw[thick] (-0.55,0.08) .. controls (-0.2,-0.17) and (0.2,-0.17) .. (0.55,0.08);
  \draw[thick] (-0.42,0.0) .. controls (-0.15,0.14) and (0.15,0.14) .. (0.42,0.0);
  \filldraw[fill=white,draw=red!65!black,line width=1.4pt] (0.78,-0.44) ellipse (0.27 and 0.12);
  \node[red!65!black] at (0.78,-1.08) {$g^n$};
\end{scope}
\end{tikzpicture}
\caption{A $2$-chain is a surface. Left: the terms $(g,h)$ and $(gh,k)$ of a $2$-chain are
triangles with their corners at the base point. They are glued along the side $gh$ (dashed), which
cancels in the boundary $\partial((g,h)+(gh,k))=g+h+k-ghk$; the remaining sides (red) make up the
boundary. Right: if $g^n=[a,b]$, the triangles $(a,b)$, $(ab,a^{-1})$ and $(aba^{-1},b^{-1})$ glue up
along their dashed sides into a pentagon. Gluing also $a$ to $a^{-1}$ and $b$ to $b^{-1}$ (the same
loops, traversed in opposite directions) gives a torus with one boundary circle, which wraps $n$
times around the loop of $g$. There are three triangles, and $-2\chi=2$.}
\label{figure:chain_surface}
\end{figure}

Now put the two steps together. By Lemma~\ref{lemma:homogenization}, $|\psi(g^n)-n\bar{\psi}(g)|
\le D(\psi)$ for each $g$, so $|\psi(c_n)/n-\bar{\psi}(c)|\le mD(\psi)/n$ where $m$ is the number
of terms of $c$. Thus the difference between $\psi(c_n)/n$ and $\bar{\psi}(c)$ disappears in the
limit, uniformly in $\psi$, and
$$4\scl(c)=\sup_\psi \frac{\bar{\psi}(c)}{D(\psi)} = \sup_{\varphi} \frac {\varphi(c)} {N(\varphi)},$$
since for a given homogeneous $\varphi$, the infimum of $D(\psi)$ over all $\psi$ with
$\bar{\psi}=\varphi$ is $N(\varphi)$ by definition. Roughly speaking, the stabilized filling norm
only sees the homogenization of $\psi$, so for a given $\varphi$ the best $\psi$ is the one of least
defect, and that defect is $N(\varphi)$. Rescaling so that $N(\varphi)=1/4$ gives the right
inequality of Proposition~\ref{proposition:two_dualities}. (In \cite{Calegari_scl} this is the
display at the end of the proof of Theorem~2.70, and Theorem~2.79 is proved in the same way for
chains; Lemma~\ref{lemma:doubling} is used only afterwards.) \qed

\begin{remark}[the chain side]\label{remark:chain_side}
Proposition~\ref{proposition:two_dualities} has a reformulation in terms of chains alone. The
Gersten norm descends to a quotient norm on $B_1^H(G)$: for $c \in B_1^H(G)$ let
$\norm{c}_{B/H}$ be the infimum of $\norm{a}_B$ over all $a \in B_1$ representing $c$. The dual of
this quotient norm consists of the functionals in the dual of $B_1$ that vanish on the chains
$g^n-ng$ and $g-hgh^{-1}$, i.e.\ of the {\em homogeneous} quasimorphisms modulo homomorphisms, with
the defect as norm. So the Hahn--Banach theorem and Theorem~\ref{theorem:Bavard} give
$\norm{c}_{B/H}=2\scl(c)$. On the other hand the {\em stabilized} Gersten norm, defined on integral
chains by $\lim_n \norm{c_n}_B/n$ and extended to $B_1^H(G)$ by homogeneity and continuity, is
$4\scl(c)$, as we just saw. Thus, on $B_1^H(G)$, the stabilized Gersten norm is exactly twice the
quotient Gersten norm. In dual terms this is precisely Proposition~\ref{proposition:two_dualities}:
the norms $D/2$ and $N$ on $Q(G)/H^1(G)$ have the same dual norm. Theorem~A says that the two norms
are themselves equal, and the content of the duality proof is the passage from the first statement
to the second.
\end{remark}

\section{Second proof: a surface from a counterexample}\label{section:proof_I}

In this section we give a proof of Theorem~A that uses nothing but linear algebra and the pants
inequality. The idea is to ask what a {\em failure} of the theorem would look like, and to discover
that it would look like a surface.

\subsection{The unknowns and the inequalities}

Let $\varphi$ be a homogeneous quasimorphism. If $D(\varphi)=0$ there is nothing to prove, so after
scaling we assume $D(\varphi)=1$ throughout this section. To avoid fractions we look for
$f:=2\psi$. Thus we want an antisymmetric function $f:G \to \R$ with
$$D(f)\le 1 \quad \text{and} \quad |f(g)-2\varphi(g)|\le 1 \text{ for all } g;$$
then $\psi:=f/2$ has $D(\psi)\le 1/2$, and $D(\psi)=1/2$ by Lemma~\ref{lemma:doubling}. It is
convenient to express both requirements using only {\em upper} bounds:
\begin{align}
f(x)+f(y)+f(z) &\le 1 & &\text{whenever } xyz=1; \label{T}\\
f(g) &\le 1+2\varphi(g) & &\text{for every } g \in G. \label{S}
\end{align}
We call an instance of (\ref{T}) a {\em triple}, and an instance of (\ref{S}) a {\em singleton};
the names count the entries on the left hand side. In the language of
\S~\ref{subsection:measures}, a triple says that $f$ assigns at most $1$ to a triangle, and a
singleton says that $f$ is not much bigger than $2\varphi$.

\begin{lemma}
An antisymmetric function $f$ satisfies all triples and singletons if and only if $D(f)\le 1$ and
$|f-2\varphi|\le 1$.
\end{lemma}
\begin{proof}
If $xyz=1$ then $z^{-1}y^{-1}x^{-1}=1$, so for antisymmetric $f$ the triple for
$(z^{-1},y^{-1},x^{-1})$ says $-f(x)-f(y)-f(z)\le 1$; and taking $z=(xy)^{-1}$ gives
$f(x)+f(y)+f(z)=f(x)+f(y)-f(xy)$. Likewise the singleton for $g^{-1}$ says $f(g) \ge 2\varphi(g)-1$,
since both $f$ and $\varphi$ are antisymmetric.
\end{proof}

Now introduce coordinates. From each pair $\lbrace r,r^{-1}\rbrace$ with $r \ne r^{-1}$ choose one
element $r$, and introduce a real variable $u_r$; set $f(r)=u_r$ and $f(r^{-1})=-u_r$. If
$g=g^{-1}$ (for instance $g=1$), antisymmetry forces $f(g)=0$. Note that $\varphi(g)=0$ for such
$g$ as well, so the singleton for $g$ reads $0 \le 1$. Now every triple and every singleton is a
linear inequality in the variables $u_r$ with {\em integer} coefficients, and each involves at most
three variables. For example, if $r$ and $r^2$ are among the chosen elements, the triple
$(r,r,r^{-2})$ reads $2u_r-u_{r^2}\le 1$.

\subsection{Finite systems suffice}

\begin{lemma}\label{lemma:finite_system}
If the system of all triples and singletons has no solution, then some finite subsystem has no
solution.
\end{lemma}
\begin{proof}
The singletons for $r$ and $r^{-1}$ together say that $u_r$ lies in the compact interval
$I_r:=[2\varphi(r)-1,2\varphi(r)+1]$. The product $\prod_r I_r$ is compact by Tychonoff's
theorem (even if $G$ is uncountable). Each triple cuts out a closed subset, since it involves only
finitely many coordinates. If no point of the product satisfies every triple, the complements of
these closed sets cover the product, so finitely many of them already cover it. Those finitely
many triples, together with the singletons for the variables they mention, form a finite system
with no solution: a solution could be extended to the remaining variables by setting each equal to
the midpoint of its interval. (Tychonoff's theorem for products of compact intervals, like the
choice of the representatives $r$, uses the axiom of choice.)
\end{proof}

\subsection{A theorem of the alternative}

The following elementary fact is the only input from linear programming. It is a version of
Farkas' lemma, and we include the proof for completeness.

\begin{alternative}
Let $A_i u \le b_i$, for $1 \le i \le k$, be finitely many linear inequalities in real variables
$u=(u_1,\cdots,u_m)$, where each row $A_i$ has integer entries and the $b_i$ are arbitrary real
numbers. Then exactly one of the following holds:
\begin{enumerate}
\item{there is a simultaneous solution; or}
\item{there are nonnegative integers $n_i$, not all zero, such that $\sum_i n_iA_i=0$ and
$\sum_i n_ib_i<0$.}
\end{enumerate}
\end{alternative}

In other words: either the system can be solved, or one can add up whole numbers of copies of the
inequalities so that every variable cancels and one is left with the absurd inequality $0 \le c$
for some $c<0$. The two alternatives evidently exclude each other.

\begin{proof}
We eliminate the variables one at a time (Fourier--Motzkin elimination). Write $v$ for the last
variable and $u'$ for the others. Keep every inequality in which $v$ does not appear. For every
pair consisting of an inequality with positive $v$-coefficient and one with negative
$v$-coefficient, say
$$av + P(u') \le b \quad \text{and} \quad -a'v + P'(u') \le b', \qquad a,a'>0,$$
add $a'$ copies of the first to $a$ copies of the second, obtaining
$a'P(u')+aP'(u')\le a'b+ab'$, in which $v$ does not appear. The new system has integer
coefficients and one fewer variable, and it has a solution if and only if the old one does:
given a solution $u'$ of the new system, every lower bound $(P'(u')-b')/a'$ on $v$ is at most every
upper bound $(b-P(u'))/a$, so $v$ can be chosen between them (or arbitrarily far in one direction,
if bounds exist only on one side). After eliminating all the variables, we are left with
inequalities of the form $0 \le c$. If the original system has no solution, one of these has
$c<0$, and unwinding how it was produced expresses it as a nonnegative integer combination of the
original inequalities.
\end{proof}

\subsection{The certificate}

Suppose now that Theorem~A fails for $\varphi$; i.e.\ that there is no $f$ as above. By
Lemma~\ref{lemma:finite_system} and the finite alternative, there is a finite list of triples
and singletons (with repetitions allowed) whose left hand sides add up to zero identically, and
whose right hand sides add up to a negative number. Let $T$ be the number of triples in the list
and $L$ the number of singletons, and let the singletons be labeled $g_1,\cdots,g_L$ (with
repetition). Each triple contributes $1$ to the right hand side, and the singleton $g_j$
contributes $1+2\varphi(g_j)$. So
\begin{equation}\label{equation:certificate}
T+L+2\sum_{j=1}^L \varphi(g_j)<0.
\end{equation}

We have used the right hand side of the certificate; now we use the left hand side. An {\em
occurrence} is one particular entry of one particular inequality in the list. A triple
$(x,y,z)$ has three occurrences, labeled $x$, $y$ and $z$, and a singleton has one. For each chosen
representative $r$ with $r \ne r^{-1}$, the coefficient of $u_r$ in the sum of the left hand sides
is the number of occurrences labeled $r$ minus the number labeled $r^{-1}$. Since this coefficient
is zero, we may choose a bijection between the occurrences labeled $r$ and those labeled $r^{-1}$.
For elements with $g = g^{-1}$ the cancellation says nothing, so take two copies of the whole list
(which doubles $T$, $L$ and the left hand side of (\ref{equation:certificate}), and so preserves
it); now the number of occurrences of each such $g$ is even, and we pair them up arbitrarily. In
this way all $3T+L$ occurrences are matched in pairs, and each pair consists of an occurrence
labeled $g$ and an occurrence labeled $g^{-1}$, for some $g$.

\subsection{The surface}\label{subsection:the_surface}

Let $X$ be a connected space with $\pi_1(X,*)=G$, for instance a presentation complex. Choose
for each $g\in G$ a based loop $\ell_g:[0,1]\to X$ representing it, in such a way that
$\ell_{g^{-1}}$ is the reverse of $\ell_g$ whenever $g\ne g^{-1}$. We build a compact oriented
surface $S$ with a map to $X$, out of three kinds of pieces (Figure~\ref{figure:pieces}):
\begin{itemize}
\item{{\bf a disk for each triple} $(x,y,z)$. Mark three disjoint closed arcs on the boundary of an
oriented disk, in this order with respect to the boundary orientation, and map them to the loops
$\ell_x$, $\ell_y$, $\ell_z$, sending the gaps between them to $*$. The boundary reads $xyz=1$, so
the map extends over the disk.}
\item{{\bf an annulus for each singleton} $(g)$. Mark one arc on the outer boundary circle of an
oriented annulus, map it to $\ell_g$ and the rest of the outer circle to $*$, and extend over the
annulus by using the same map on every concentric circle. The inner circle, with its boundary
orientation, then represents $g^{-1}$; it will remain a boundary component of $S$.}
\item{{\bf a band for each matched pair} of occurrences, labeled $g$ and $g^{-1}$. Glue the two
ends $\lbrace 0\rbrace\times[0,1]$ and $\lbrace 1\rbrace\times[0,1]$ of a rectangle
$[0,1]\times[0,1]$ to the two marked arcs, compatibly with the orientations; then the end $s=0$ sees
$\ell_g(t)$, and the end $s=1$ sees $\ell_{g^{-1}}(1-t)$. If $g\ne g^{-1}$ these agree, and we map
$(s,t)$ to $\ell_g(t)$. If $g=g^{-1}$, the two ends see $\ell_g$ and its reverse, which are
homotopic rel endpoints because $g=g^{-1}$; map the band by such a homotopy $H$, with
$H(0,t)=\ell_g(t)$, $H(1,t)=\ell_g(1-t)$ and $H(s,0)=H(s,1)=*$. In either case the two free sides
of the band map to $*$.}
\end{itemize}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,line join=round]
  \filldraw[fill=teal!25,draw=black] (1.250,-0.508) .. controls (2.151,-0.288) and (2.727,-0.288) .. (3.628,-0.508) arc[start angle=-13.741,end angle=13.741,radius=2.1397]  .. controls (2.727,0.288) and (2.151,0.288) .. (1.250,0.508) arc[start angle=-193.741,end angle=-166.259,radius=2.1397] -- cycle;
  \filldraw[fill=teal!8,draw=black] (1.250,-0.508) arc[start angle=-166.259,end angle=-193.741,radius=2.1397] arc[start angle=-103.741,end angle=-136.259,radius=2.9599] arc[start angle=-46.259,end angle=-73.741,radius=2.1397] arc[start angle=16.259,end angle=-16.259,radius=2.9599] arc[start angle=73.741,end angle=46.259,radius=2.1397] arc[start angle=136.259,end angle=103.741,radius=2.9599] -- cycle;
  \filldraw[fill=teal!8,draw=black] (3.628,0.508) arc[start angle=13.741,end angle=-13.741,radius=2.1397] arc[start angle=76.259,end angle=54.424,radius=2.9599] arc[start angle=-125.576,end angle=125.576,radius=1.2000] arc[start angle=-54.424,end angle=-76.259,radius=2.9599] -- cycle;
  \filldraw[fill=white,draw=black] (5.265,0) circle(0.580);
  \draw[edge] (1.250,-0.508) arc[start angle=-166.259,end angle=-193.741,radius=2.1397];
  \draw[edge] (-0.185,1.337) arc[start angle=-46.259,end angle=-73.741,radius=2.1397];
  \draw[edge] (-1.065,-0.829) arc[start angle=73.741,end angle=46.259,radius=2.1397];
  \draw[edge] (3.628,0.508) arc[start angle=13.741,end angle=-13.741,radius=2.1397];
  \draw[cuff] (5.265,0) ++(150:0.580) arc[start angle=150,end angle=-210,radius=0.580];
  \node at (-0.100,0) {disk};
  \node at (-0.745,1.290) {$y$};
  \node at (-0.745,-1.290) {$z$};
  \node[left] at (1.139,0) {$x$};
  \node[right] at (3.739,0) {$x^{-1}$};
  \node at (2.439,0) {band};
  \node at (2.439,0.643) {\small constant};
  \node at (2.439,-0.643) {\small constant};
  \node[red!65!black] at (5.265,0) {$x$};
  \node at (5.345,1.500) {annulus};
\end{tikzpicture}
\caption{The pieces of the surface. A disk for a triple $(x,y,z)$, an annulus for a singleton
$(g)$, and a band joining an occurrence of $x$ (on a disk) to an occurrence of $x^{-1}$ (here on
the annulus of the singleton $(x^{-1})$). The inner circle of the annulus reads $x$.}
\label{figure:pieces}
\end{figure}

After all the bands are attached, we obtain a compact oriented surface $S$, possibly
disconnected, with a map to $X$. Its boundary consists of the $L$ inner circles of the annuli,
reading $g_1^{-1},\cdots,g_L^{-1}$, together with some other circles made up of gaps and free sides
of bands, all of which map to the base point $*$. We keep these constant circles; they cost
nothing in what follows.

\subsection{Euler characteristic, and the contradiction}

Each disk has Euler characteristic $1$, each annulus has Euler characteristic $0$, and attaching a
band along two disjoint arcs lowers the Euler characteristic by $1$. There are $(3T+L)/2$ bands,
so
$$\chi(S) = T - \frac {3T+L} 2 = -\frac {T+L} 2.$$
The same count applies to each component of $S$ separately (each band has both ends in one
component), and every component contains at least one disk or annulus; so every component has
negative Euler characteristic. Thus the pants inequality (Lemma~\ref{lemma:pants_inequality})
applies. The constant boundary circles contribute $\varphi(1)=0$, and the inner circles contribute
$\varphi(g_j^{-1})=-\varphi(g_j)$. Therefore
$$-\sum_{j=1}^L \varphi(g_j) \le -\chi(S)D(\varphi) = \frac {T+L} 2,$$
i.e.\ $T+L+2\sum_j\varphi(g_j)\ge 0$. This contradicts (\ref{equation:certificate}). So the system
of triples and singletons has a solution $f$, and $\psi=f/2$ satisfies $D(\psi)\le 1/2$ and
$|\psi-\varphi|\le 1/2$. It is antisymmetric by construction. This proves Theorem~A. \qed

\medskip

Why do the numbers come out exactly right? In the surface built from a certificate, every row of
the certificate, whether a triple or a singleton, contributes exactly $1/2$ to $-\chi(S)$: a disk
contributes $1$, and its three half-bands contribute $-3/2$; an annulus contributes $0$, and its
half-band contributes $-1/2$. In other words, {\em each triangle in the certificate is exactly half
a pair of pants}. The pants inequality allows $\varphi$ to put $D(\varphi)$ on each pair of pants,
hence $D(\varphi)/2$ on each row; and that is exactly the amount we asked $\psi$ to put on each
triangle. If we had asked for a smaller defect, the right hand sides would no longer balance, and
indeed the doubling inequality shows that no smaller defect is possible.

\subsection{An example}

Let $x,y$ be free generators of a free subgroup of $G$, and abbreviate
$p:=xy$, $q:=xyx^{-1}$ and $w:=[x,y]=xyx^{-1}y^{-1}$. Consider the following four rows; the
products in the first three rows are $1$ because $xy=p$, $px^{-1}=q$ and $qy^{-1}=w$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{clll}
\toprule
row & entries & left hand side & right hand side \\
\midrule
1 & $(x,y,p^{-1})$ & $f(x)+f(y)-f(p)$ & $1$ \\
2 & $(p,x^{-1},q^{-1})$ & $f(p)-f(x)-f(q)$ & $1$ \\
3 & $(q,y^{-1},w^{-1})$ & $f(q)-f(y)-f(w)$ & $1$ \\
4 & $(w)$ & $f(w)$ & $1+2\varphi(w)$ \\
\midrule
 & sum & $0$ & $4+2\varphi(w)$ \\
\bottomrule
\end{tabular}
\end{center}
The left hand sides cancel, so this list would be a certificate if $\varphi(w)<-2$. The matching
pairs $p$ between rows 1 and 2, $q$ between rows 2 and 3, $x$ between rows 1 and 2, $y$ between
rows 1 and 3, and $w$ between rows 3 and 4. The surface is assembled in
Figure~\ref{figure:commutator}. Gluing the three disks along the $p$- and $q$-bands gives a disk
whose boundary reads $x, y, x^{-1}, y^{-1}, w^{-1}$. The $x$-band and the $y$-band join
interleaved arcs, and produce a torus with one boundary component, reading $w^{-1}$; and the last
band joins this to the annulus. The result is a torus with two boundary components, one constant
and one reading $w^{-1}$, so $\chi(S)=-2=-(T+L)/2$. The pants inequality gives
$-\varphi(w)\le 2$, so $4+2\varphi(w)\ge 0$, and this list is not a certificate after all. (Of
course one knows more directly that $|\varphi([x,y])|\le D(\varphi)=1$.)

\begin{figure}[htpb]
\centering
\input{figs/fig_commutator}
\caption{The surface built from the four rows of the example. Left: the three disks, glued along
the $p$- and $q$-bands (shrunk to diagonals), form a pentagon. Right: the $x$- and $y$-bands
(teal) join interleaved arcs and make a handle; the red band joins the arc $w^{-1}$ to the annulus
of the singleton $(w)$. The crossing of the two teal bands is only in the drawing.}
\label{figure:commutator}
\end{figure}

\subsection{Relation to the duality proof}

The surface proof is a finite version of the duality proof of \S~\ref{section:duality}.
Lemma~\ref{lemma:finite_system} plays the role of Lemma~\ref{lemma:compactness}, and the finite
alternative plays the role of the Hahn--Banach theorem. The triples of a certificate form an
integral $2$-chain $\sum (x,y)$ (one term for each triple $(x,y,z)$, with $z=(xy)^{-1}$). Its
boundary $\sum(x+y-xy)$ is, as an element of $B_1^H(G)$ (where $g^{-1}=-g$), the sum of the
triples' entries $\sum(x+y+z)$; and the cancellation in the left hand side of the certificate says
exactly that this sum is $-\sum_j g_j$, minus the chain of singleton labels. The surface of
\S~\ref{subsection:the_surface} is the surface associated to this $2$-chain, exactly as in the proof
that $\norm{c_n}_B/n \ge 4\scl(c)$ asymptotically. Finally the pants inequality is the left
inequality of Proposition~\ref{proposition:two_dualities}.

\section{Third proof: averaging along random walks}\label{section:proof_II}

In this section we construct a minimizer for Theorem~A explicitly, and prove Theorem~B. Until
\S~\ref{subsection:arbitrary} the group $G$ is countable. Throughout, $\varphi$ is a homogeneous
quasimorphism and $D:=D(\varphi)$. Nothing from \S\S~\ref{section:duality}--\ref{section:proof_I}
is used.

\subsection{Walks and connectors}

Fix a probability measure $\mu$ on $G$ with the following three properties:
\begin{enumerate}
\item{$\mu$ is {\em symmetric}: $\mu(g)=\mu(g^{-1})$ for all $g$;}
\item{$\mu$ has {\em full support}: $\mu(g)>0$ for every $g$, {\em including} $g=1$; and}
\item{$\mu$ has {\em finite first moment} for $\varphi$: $\sum_g \mu(g)|\varphi(g)|<\infty$.}
\end{enumerate}
Such measures exist: enumerate $G=\lbrace g_1,g_2,\cdots\rbrace$, set
$w(g_j):=2^{-j}/(1+|\varphi(g_j)|)$, and let $\mu(g)$ be proportional to $w(g)+w(g^{-1})$. (The
condition $\mu(1)>0$ will be used in Lemma~\ref{lemma:insertion}; see
Remark~\ref{remark:finite_support} for walks with finite support.)

Let $Z_1,Z_2,\cdots$ be independent random elements of $G$, each with law $\mu$, and let
$W_k:=Z_1Z_2\cdots Z_k$ (with $W_0=1$). This is the {\em random walk} on $G$ with step
distribution $\mu$. Since $W_k^{-1}=Z_k^{-1}\cdots Z_1^{-1}$ is again a product of $k$ independent
$\mu$-random elements, the law of $W_k$ is symmetric. Since
$|\varphi(W_k)| \le \sum_i|\varphi(Z_i)| + (k-1)D$, the random variable $\varphi(W_k)$ is integrable,
and $\E\,\varphi(W_k)=0$ because $\varphi$ is antisymmetric and the law of $W_k$ is symmetric.

Fix an integer $N \ge 1$. A {\em connector} is a random product $X:=W_I$, where the length $I$ is
chosen uniformly from $\lbrace 0,1,\cdots,N-1 \rbrace$, independently of the steps. Its law is
$\frac 1 N \sum_{j<N} \mu^{*j}$, which is symmetric. Throughout this section $X$, $Y$ (and later
$X_1$, $X_2$, $X_3$) denote independent connectors, each built from its own steps and its own
length. Conditional on their lengths $I=i$ and $J=j$, the product $XY$ is a product of $i+j$
independent steps, so $\E\,\varphi(XY)=0$.

\begin{definition}
For $g \in G$ let $\psi_N(g):=\E\,\varphi(gXY)$.
\end{definition}

Think of $\psi_N(g)$ as the average value of $\varphi$ on $g$ followed by a random ``tail'' $XY$
(Figure~\ref{figure:tail}). For each $g$ define the bounded function
$$H_g(w):=\varphi(gw)-\varphi(w)-\varphi(g), \qquad |H_g| \le D.$$
Since $\E\,\varphi(XY)=0$, we have
\begin{equation}\label{equation:psi_N_H}
\psi_N(g)-\varphi(g)=\E\, H_g(XY).
\end{equation}
So the unbounded part of $\varphi(gXY)$, namely $\varphi(XY)$, averages away, and what is left is
the average of the bounded discrepancy $H_g$.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\pgfmathsetseed{4}
\begin{scope}
  \coordinate (s) at (0,0); \coordinate (g) at (1.3,0); \coordinate (x) at (4.4,0.15); \coordinate (y) at (7.6,0.0);
  \draw[edge] (s)--(g) node[midway,above=2pt] {$g$};
  \draw[teal!70!black,thick,decorate,decoration={random steps,segment length=5pt,amplitude=3.5pt}] (g)--(x);
  \draw[black!55,thick,decorate,decoration={random steps,segment length=5pt,amplitude=3.5pt}] (x)--(y);
  \node[teal!70!black] at (2.85,0.55) {$X$};
  \node[black!60] at (6.0,0.55) {$Y$};
  \foreach \p in {s,g,x,y} \fill (\p) circle (1.6pt);
  \node[left] at (s) {$1$}; \node[right] at (y) {$gXY$};
\end{scope}
\begin{scope}[shift={(0,-1.5)}]
  \coordinate (s) at (0,0); \coordinate (g) at (1.3,0); \coordinate (x) at (4.4,0.15);
  \coordinate (h) at (5.5,0.15); \coordinate (y) at (8.7,0.0);
  \draw[edge] (s)--(g) node[midway,above=2pt] {$g$};
  \draw[teal!70!black,thick,decorate,decoration={random steps,segment length=5pt,amplitude=3.5pt}] (g)--(x);
  \draw[cuff] (x)--(h) node[midway,above=2pt] {$h$};
  \draw[black!55,thick,decorate,decoration={random steps,segment length=5pt,amplitude=3.5pt}] (h)--(y);
  \node[teal!70!black] at (2.85,0.55) {$X$};
  \node[black!60] at (7.1,0.55) {$Y$};
  \foreach \p in {s,g,x,h,y} \fill (\p) circle (1.6pt);
  \node[left] at (s) {$1$}; \node[right] at (y) {$gXhY$};
\end{scope}
\end{tikzpicture}
\caption{Top: $\psi_N(g)$ is the average of $\varphi$ over $g$ followed by a random tail $XY$, made
of two connectors of independent random lengths. Bottom: inserting a letter $h$ between the two
connectors. Lemma~\ref{lemma:separation} says that on average, for long connectors, the inserted
letter contributes exactly $\psi_N(h)$.}
\label{figure:tail}
\end{figure}

\begin{lemma}\label{lemma:psi_N_basic}
Each $\psi_N$ is antisymmetric, and $|\psi_N(g)-\varphi(g)|\le D$ for all $g$.
\end{lemma}
\begin{proof}
The bound is (\ref{equation:psi_N_H}). For antisymmetry, Lemma~\ref{lemma:class_function} gives
$\psi_N(g^{-1})=\E\,\varphi(g^{-1}XY)=-\E\,\varphi(Y^{-1}X^{-1}g)=-\E\,\varphi(gY^{-1}X^{-1})$,
and $(Y^{-1},X^{-1})$ has the same joint law as $(X,Y)$.
\end{proof}

Why two connectors? Increasing the length of a single connector by one barely changes the
average over lengths; this will give harmonicity. And conditional on the total length $I+J$, the
place where $X$ ends and $Y$ begins is random; this will let us insert a prescribed element between
the two walks without being noticed.

\subsection{Harmonicity}

A function $\psi$ on $G$ is {\em right $\mu$-harmonic} if $\psi(g)=\E\,\psi(gZ)$, and {\em left
$\mu$-harmonic} if $\psi(g)=\E\,\psi(Zg)$, for every $g$, where $Z$ has law $\mu$. For an
antisymmetric function and a symmetric $\mu$ the two conditions are equivalent (invert $g$).

\begin{lemma}\label{lemma:almost_harmonic}
Let $Z$ be a $\mu$-random element independent of everything else. Then for every $g$,
$$|\E\,\psi_N(gZ)-\psi_N(g)|\le 2D/N \quad\text{and}\quad |\E\,\psi_N(Zg)-\psi_N(g)|\le 2D/N.$$
\end{lemma}
\begin{proof}
We have $\E\,\psi_N(gZ)=\E\,\varphi(gZXY)$, and $ZXY$ is a product of independent steps, so
$\E\,\varphi(ZXY)=0$. Hence by the definition of $H_g$,
$$\E\,\psi_N(gZ)-\psi_N(g)=\E\, H_g(ZXY)-\E\, H_g(XY).$$
Let $b_k:=\E\,H_g(W_k)$, so that $|b_k| \le D$. Conditional on $J=j$, the two expectations on the
right are $\frac 1 N\sum_{i<N} b_{i+j+1}$ and $\frac 1 N\sum_{i<N}b_{i+j}$: averages of $N$
consecutive terms, starting at $b_{j+1}$ and at $b_j$. Their difference telescopes to
$(b_{j+N}-b_j)/N$. This proves the first estimate. For the second,
$\E\,\psi_N(Zg)=\E\,\varphi(ZgXY)=\E\,\varphi(gXYZ)$ by Lemma~\ref{lemma:class_function}, and the
same argument, conditioning on $I$ instead of $J$, applies to $XYZ$ and $XY$.
\end{proof}

\begin{lemma}\label{lemma:harmonic_limit}
Some subsequence of $\psi_N$ converges pointwise to an antisymmetric function $\psi$ with
$|\psi-\varphi|\le D$, which is both left and right $\mu$-harmonic.
\end{lemma}
\begin{proof}
For each $g$, the values $\psi_N(g)$ lie in the compact interval $[\varphi(g)-D,\varphi(g)+D]$.
Since $G$ is countable, a diagonal argument gives a subsequence converging at every $g$. The limit
is antisymmetric and within $D$ of $\varphi$. For fixed $g$ the random variables $\psi_N(gZ)$ are
dominated by $|\varphi(gZ)|+D\le |\varphi(g)|+|\varphi(Z)|+2D$, which is integrable, so by
dominated convergence and Lemma~\ref{lemma:almost_harmonic} we get $\psi(g)=\E\,\psi(gZ)$, and
likewise on the left.
\end{proof}

\subsection{Uniqueness}

\begin{lemma}[two-sided Liouville]\label{lemma:liouville}
Let $u$ be a bounded function on $G$ that is both left and right $\mu$-harmonic. Then $u$ is
constant.
\end{lemma}
\begin{proof}
Fix $h \in G$ and $m \ge 1$, and a position $1\le j\le m$. We claim that
$\E[u(W_m) \mid Z_j=h] = u(h)$. Indeed, once $Z_j=h$ is fixed, we can average out $Z_1$ using
left harmonicity, then $Z_2$, and so on up to $Z_{j-1}$; then average out $Z_m$, $Z_{m-1}$,
$\cdots$, $Z_{j+1}$ using right harmonicity. For example
$$\E\, u(Z_1Z_2hZ_4Z_5)=\E\, u(Z_2hZ_4Z_5)=\E\, u(hZ_4Z_5)=\E\, u(hZ_4)=u(h).$$
Since $\mu(h)>0$ we can rewrite the claim as $u(h)=\E[u(W_m)\mathbf{1}_{Z_j=h}]/\mu(h)$, and
averaging over $j$ gives
$$u(h)=\E[u(W_m)\rho_m], \qquad \rho_m:=\frac {\#\lbrace j\le m : Z_j=h\rbrace}{m\mu(h)}.$$
The numerator of $\rho_m$ is a sum of $m$ independent indicator functions, each with mean $\mu(h)$
and variance $\mu(h)(1-\mu(h))$, so $\E \rho_m=1$ and $\E(\rho_m-1)^2=(\mu(h)^{-1}-1)/m$. On the
other hand $\E\,u(W_m)=u(1)$ by harmonicity. Subtracting,
$$|u(h)-u(1)|=|\E[u(W_m)(\rho_m-1)]| \le \norm{u}_\infty\sqrt{(\mu(h)^{-1}-1)/m},$$
which tends to $0$ as $m \to \infty$.
\end{proof}

The idea is that the value of a bounded two-sided harmonic function at $h$ can be read off from a
long random word by weighting it according to how often the letter $h$ appears; but by the law of
large numbers, that frequency is nearly the same (namely $\mu(h)$) for almost every long word. A
bounded function that is harmonic on one side only need not be constant; such functions are
described by the Poisson boundary of the walk \cite{Kaimanovich_Vershik}. It is the two-sidedness
that matters.

\begin{corollary}\label{corollary:unique}
There is exactly one antisymmetric $\mu$-harmonic function at bounded distance from $\varphi$. We
denote it $\psi_\mu$. The whole sequence $\psi_N$ converges pointwise to $\psi_\mu$.
\end{corollary}
\begin{proof}
Existence is Lemma~\ref{lemma:harmonic_limit}. If $\psi,\psi'$ are two such functions, then
$u=\psi-\psi'$ is bounded, antisymmetric and (since $\mu$ is symmetric) harmonic on both sides, so
it is constant by Lemma~\ref{lemma:liouville}, and the constant is $u(1)=0$. Finally every
subsequence of $\psi_N$ has a further subsequence converging to such a function, so the whole
sequence converges to $\psi_\mu$.
\end{proof}

This proves part (1) of Theorem~B, together with the formula
$\psi_\mu(g)=\lim_N \E\,\varphi(gXY)$.

\subsection{Inserting a letter}

The next lemma is the key point; it is where the law of large numbers comes in.

\begin{lemma}[insertion]\label{lemma:insertion}
For $u \in G$ write $c_u:=\sqrt{\mu(u)^{-1}-1}$. Then for every bounded function $H$ on $G$ and
every $h \in G$,
$$|\E\, H(XhY)-\E\, H(XY)| \le \norm{H}_\infty(c_h+c_1)\sqrt{2/N}.$$
\end{lemma}
\begin{proof}
Condition on the total length $I+J=n$. All pairs $(i,n-i)$ with $0\le i,n-i<N$ had probability
$1/N^2$, so conditionally $I$ is uniform on the set $A_n:=\lbrace i : 0\le i<N, \; 0\le n-i<N
\rbrace$, which has $m_n:=\min(n+1,2N-1-n)$ elements.

Let $W:=Z_1\cdots Z_{n+1}$ be a product of $n+1$ independent steps. For $i \in A_n$ and $u\in G$,
the law of $W$ {\em conditioned on} $Z_{i+1}=u$ is the law of $XuY$ conditioned on $I=i$ and
$J=n-i$: the steps before position $i+1$ make up $X$ and the steps after it make up $Y$
(Figure~\ref{figure:insertion}). Since conditioning on an event of probability $\mu(u)$ amounts
to multiplying by its indicator and dividing by $\mu(u)$,
$$\E[H(XuY) \mid I+J=n] = \E[H(W)\rho_u], \qquad \rho_u := \frac 1 {m_n} \sum_{i\in A_n}
\frac {\mathbf{1}_{Z_{i+1}=u}} {\mu(u)}.$$
As in the proof of Lemma~\ref{lemma:liouville}, $\E \rho_u=1$ and $\E(\rho_u-1)^2=c_u^2/m_n$, so
$|\E[H(XuY)\mid I+J=n]-\E\, H(W)| \le \norm{H}_\infty c_u/\sqrt{m_n}$. Apply this with $u=h$ and
with $u=1$ (here we use $\mu(1)>0$; note that $X1Y=XY$) and subtract:
$$|\E[H(XhY)-H(XY) \mid I+J=n]| \le \norm{H}_\infty(c_h+c_1)/\sqrt{m_n}.$$
Finally $I+J=n$ has probability $m_n/N^2$, and by the Cauchy--Schwarz inequality
$$\sum_{n=0}^{2N-2} \frac {m_n}{N^2}\cdot\frac 1 {\sqrt{m_n}} = \frac 1 {N^2}\sum_n \sqrt{m_n}
\le \frac 1 {N^2}\sqrt{(2N-1)\textstyle{\sum_n} m_n} = \frac {\sqrt{2N-1}} N \le \sqrt{2/N}.$$
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.86cm,y=.70cm]
\foreach \i in {2,...,5}{
 \node[left] at (.2,5-\i) {\small $I=\i$};
 \foreach \j in {1,...,8}{
 \ifnum\j=\numexpr\i+1\relax\fill[red!14] (\j-.45,5-\i-.39)rectangle(\j+.45,5-\i+.39);
 \node[red!65!black] at (\j,5-\i) {$h$};
 \else
 \ifnum\j>\i\fill[black!8] (\j-.45,5-\i-.39)rectangle(\j+.45,5-\i+.39);
 \else\fill[teal!15] (\j-.45,5-\i-.39)rectangle(\j+.45,5-\i+.39);\fi
 \node at (\j,5-\i) {$Z_{\j}$};\fi}}
 \foreach \j in {1,...,8}\node[teal!70!black] at (\j,4){\small\j};
 \foreach \i in {2,...,5}\node[right] at (8.65,5-\i){\small $J=\number\numexpr7-\i\relax$};
\end{tikzpicture}
\caption{Inserting $h$ into a walk of total length $n+1$ (here $N=6$ and $n=7$). Given the total,
the position of the inserted letter is uniform among $m_n$ possibilities (here $4$). Steps before
it make up $X$, steps after it make up $Y$.}
\label{figure:insertion}
\end{figure}

So a bounded function of a long random product cannot tell whether a fixed letter has been
inserted at a random place. This is a weak form of the ergodicity of the shift on sequences of
letters: the frequency of the letter $h$ in a typical long word is $\mu(h)$, wherever we look.

\begin{lemma}[separation]\label{lemma:separation}
For all $g,h \in G$,
$$\lim_{N \to \infty} \E\,\varphi(gXhY) = \psi_\mu(g)+\psi_\mu(h).$$
\end{lemma}
\begin{proof}
By definition of $H_g$,
$$\E\, H_g(XhY) = \E\,\varphi(gXhY)-\E\,\varphi(XhY)-\varphi(g), \qquad
\E\, H_g(XY) = \psi_N(g)-\varphi(g).$$
By Lemma~\ref{lemma:class_function}, and because $X$ and $Y$ are independent with the same law,
$\E\,\varphi(XhY)=\E\,\varphi(hYX)=\E\,\varphi(hXY)=\psi_N(h)$. Subtracting the two displayed
identities and applying Lemma~\ref{lemma:insertion} with $H=H_g$,
$$|\E\,\varphi(gXhY)-\psi_N(g)-\psi_N(h)| \le D(c_h+c_1)\sqrt{2/N}.$$
Now let $N\to\infty$ and use Corollary~\ref{corollary:unique}.
\end{proof}

The point is that $\varphi(gXhY)$ itself is not bounded, so Lemma~\ref{lemma:insertion} cannot be
applied to it directly. Instead we subtract $\varphi(XhY)$ to obtain a bounded observer $H_g$, which
loses track of the inserted letter; and the term we subtracted records the entire contribution
$\psi_N(h)$ of that letter.

\subsection{Closing two triangles}

OK, now we can close up two triangles. Take two copies of the triangle with vertices $1$, $g$,
$gh$, and join corresponding corners by three independent connectors, as in
Figure~\ref{figure:closing}: the corner $1$ of the first copy to the corner $1$ of the second, $gh$
to $g$, and $g$ to $gh$. The result is a pair of pants. Each of its three boundary components runs
along one side of each triangle, and along two connectors. As $N \to \infty$ the connectors wash
out, and by Lemma~\ref{lemma:separation} each boundary component contributes, on average, the
values of $\psi_\mu$ on the two sides it runs along. So in the limit the pair of pants measures
each triangle once, and the two triangles together fit under the defect bound for a single pair of
pants. Here is the proof. (Formally the proof uses only the identity $C_1C_2C_3=1$ below, but the
picture is the reason it holds.)

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1.14cm,y=1.12cm,>=Stealth,thick]
\foreach \i/\x/\y in {1/2.65/1.25,2/1.35/0,3/2.65/-1.25}{
  \coordinate (a\i) at (-\x,\y);
  \coordinate (b\i) at (\x,\y);
  \fill[teal!28] ($(a\i)+(0,.14)$)--($(b\i)+(0,.14)$)--($(b\i)-(0,.14)$)--($(a\i)-(0,.14)$)--cycle;
  \draw[teal!70!black,thin] ($(a\i)+(0,.14)$)--($(b\i)+(0,.14)$) ($(a\i)-(0,.14)$)--($(b\i)-(0,.14)$);
  \draw[->,color=teal!50!black] ($(a\i)!.38!(b\i)$)--($(a\i)!.62!(b\i)$);
}
\node[teal!50!black,above=3pt] at ($(a1)!.5!(b1)+(0,.1)$) {$X_1$};
\node[teal!50!black,below=2pt] at ($(a2)!.5!(b2)-(0,.1)$) {$X_2$};
\node[teal!50!black,below=3pt] at ($(a3)!.5!(b3)-(0,.1)$) {$X_3$};
\filldraw[draw=black,fill=black!6] (a1)--(a3)--(a2)--cycle;
\filldraw[draw=black,fill=black!6] (b1)--(b2)--(b3)--cycle;
\foreach \s/\i/\j in {a/1/3,a/3/2,a/2/1,b/1/2,b/2/3,b/3/1}{
  \draw[->,red!65!black,line width=1.3pt] ($(\s\i)!.32!(\s\j)$)--($(\s\i)!.61!(\s\j)$);
}
\foreach \s in {a,b}{\foreach \i in {1,2,3}{\fill (\s\i) circle(1.7pt);}}
\node[left=4pt] at (a1) {$1$};
\node[left=4pt] at (a3) {$g$};
\node at (-1.08,0.3) {$gh$};
\node[right=4pt] at (b1) {$1$};
\node[right=4pt] at (b3) {$gh$};
\node at (1.1,0.3) {$g$};
\node[red!65!black,font=\small] at (-3.0,0) {$g$};
\node[red!65!black,font=\small] at (-1.72,-0.83) {$h$};
\node[red!65!black,font=\small] at (-1.38,0.8) {$(gh)^{-1}$};
\node[red!65!black,font=\small] at (1.72,0.84) {$g$};
\node[red!65!black,font=\small] at (1.72,-0.83) {$h$};
\node[red!65!black,font=\small] at (3.27,0) {$(gh)^{-1}$};
\node[red!65!black] at (0,.66) {$C_1$};
\node[red!65!black] at (0,-.8) {$C_2$};
\node[red!65!black] at (0,-2.15) {$C_3$ (the outer boundary)};
\end{tikzpicture}
\caption{Two copies of the triangle $1,g,gh$, joined at their corners by three independent random
connectors (the bands $X_1,X_2,X_3$), make a pair of pants. Corners are labeled in black, sides in
red. Each of the three boundary components $C_1,C_2,C_3$ runs along one side of each triangle and
along two connectors. The orientations shown are those induced by the pants; both triangles read
$g,h,(gh)^{-1}$ in this orientation.}
\label{figure:closing}
\end{figure}

\begin{proposition}\label{proposition:half}
$D(\psi_\mu)\le D/2$.
\end{proposition}
\begin{proof}
Fix $g,h\in G$, and let $X_1,X_2,X_3$ be independent connectors. Define
$$U_1:=X_1,\qquad U_2:=ghX_2g^{-1},\qquad U_3:=gX_3(gh)^{-1}$$
and $C_i:=U_iU_{i+1}^{-1}$, with indices taken mod $3$. Then $C_1C_2C_3=1$ identically, so by
antisymmetry
$$|\varphi(C_1)+\varphi(C_2)+\varphi(C_3)|=|\varphi(C_1)+\varphi(C_2)-\varphi(C_1C_2)|\le D$$
for {\em every} outcome of the random choices. Up to conjugation (which does not change $\varphi$),
$$C_1 \sim (gh)^{-1}\,X_1\,g\,X_2^{-1},\qquad C_2 \sim h\,X_2\,h\,X_3^{-1},\qquad
C_3 \sim g\,X_3\,(gh)^{-1}\,X_1^{-1}.$$
In each case the two connectors that appear, $X_i$ and $X_{i+1}^{-1}$, are independent with the
law of a connector. So Lemma~\ref{lemma:separation} gives
$$\lim_N \E\,\varphi(C_1)=\psi_\mu(g)-\psi_\mu(gh),\quad \lim_N\E\,\varphi(C_2)=2\psi_\mu(h),\quad
\lim_N\E\,\varphi(C_3)=\psi_\mu(g)-\psi_\mu(gh).$$
Adding,
$$2\bigl(\psi_\mu(g)+\psi_\mu(h)-\psi_\mu(gh)\bigr) = \lim_N \E\bigl(\varphi(C_1)+\varphi(C_2)+
\varphi(C_3)\bigr) \in [-D,D].$$
Since $g$ and $h$ were arbitrary, $D(\psi_\mu)\le D/2$.
\end{proof}

\begin{proof}[Proof of Theorem~A for countable groups]
The function $\psi_\mu$ is antisymmetric, at bounded distance from $\varphi$, and has
$D(\psi_\mu)\le D/2$ by Proposition~\ref{proposition:half}. By Lemma~\ref{lemma:doubling},
$D(\psi_\mu)=D/2$, and by Lemma~\ref{lemma:homogenization}, $|\psi_\mu-\varphi|\le D/2$.
\end{proof}

This also proves part (3) of Theorem~B.

\begin{remark}[one good pair of pants]
The argument shows a little more. If the triangle $1,g,gh$ is nearly extremal for $\psi_\mu$, say
$\delta\psi_\mu(g,h)\ge D/2-\epsilon$, then $\Sigma_N:=\sum_i\varphi(C_i)$ satisfies
$D-\Sigma_N\ge 0$ always and $\lim_N\E(D-\Sigma_N)\le 2\epsilon$, so by Markov's inequality
$\limsup_N \Prob(\Sigma_N\le D-\eta) \le 2\epsilon/\eta$ for every $\eta>0$. So the random pair of
pants is, with high probability, nearly extremal for $\varphi$, even though the values of $\varphi$
on its individual boundary components are large and random.
\end{remark}

\subsection{Arbitrary groups}\label{subsection:arbitrary}

Only the construction used countability. For an arbitrary group $G$ consider the compact product
$\prod_{g\in G} [\varphi(g)-D/2,\varphi(g)+D/2]$, and in it the closed conditions
$\psi(g^{-1})=-\psi(g)$ and $|\psi(g)+\psi(h)-\psi(gh)|\le D/2$. Any finitely many of these
conditions mention only finitely many elements of $G$; let $G_0$ be the (countable) subgroup they
generate. The restriction $\varphi|G_0$ is a homogeneous quasimorphism with $D(\varphi|G_0)\le D$,
so the countable case gives an antisymmetric $\psi_0$ on $G_0$ at bounded distance from
$\varphi|G_0$ with $D(\psi_0)\le D/2$; and by Lemma~\ref{lemma:homogenization},
$|\psi_0-\varphi|\le D(\psi_0)\le D/2$ on $G_0$. Extending $\psi_0$ by $\varphi$ outside $G_0$
gives a point of the product satisfying the given finitely many conditions. By compactness, some
point satisfies all of them, and this is a minimizer for Theorem~A. For uncountable groups the
minimizer obtained this way is not explicit. This completes the random walk proof. \qed

\subsection{Harmonic representatives minimize the defect}

We now prove part (2) of Theorem~B: harmonic averaging cannot increase the defect of {\em any}
bounded perturbation of $\varphi$. This uses the insertion lemma once more, but not
Proposition~\ref{proposition:half} or Theorem~A.

\begin{proposition}\label{proposition:minimizes}
Let $G$ and $\mu$ be as above. If $\psi$ is any function at bounded distance from $\varphi$, then
$D(\psi_\mu)\le D(\psi)$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lemma:antisymmetrization} we may replace $\psi$ by its antisymmetrization, so we
assume $\psi$ is antisymmetric; then $b:=\psi-\varphi$ is bounded and antisymmetric. For
independent connectors $X,Y$ define
$$Q_N(g):=\E\,\psi(X^{-1}gY).$$
We claim that $Q_N(g)\to\psi_\mu(g)$. First, $\E\,\varphi(X^{-1}gY)=\E\,\varphi(gYX^{-1})=\psi_N(g)$,
by Lemma~\ref{lemma:class_function} and because $(Y,X^{-1})$ has the same law as $(X,Y)$. Next,
applying Lemma~\ref{lemma:insertion} to the bounded function $b$ and the pair $(X^{-1},Y)$, which has
the same law as $(X,Y)$,
$$|\E\, b(X^{-1}gY)-\E\, b(X^{-1}Y)|\le \norm{b}_\infty(c_g+c_1)\sqrt{2/N}.$$
And $\E\, b(X^{-1}Y)=0$, since exchanging $X$ and $Y$ replaces $X^{-1}Y$ by its inverse and $b$ is
antisymmetric. So $Q_N(g)-\psi_N(g)\to 0$, proving the claim.

To estimate the defect of $Q_N$, take three independent connectors $X,Y,Z$, and set
$$U:=X^{-1}gY,\qquad V:=Y^{-1}hZ,\qquad UV=X^{-1}ghZ.$$
Each of the pairs $(X,Y)$, $(Y,Z)$, $(X,Z)$ has the law of a pair of independent connectors, so
$$Q_N(g)+Q_N(h)-Q_N(gh)=\E\bigl(\psi(U)+\psi(V)-\psi(UV)\bigr)\in[-D(\psi),D(\psi)].$$
Letting $N \to \infty$ gives $|\delta\psi_\mu(g,h)|\le D(\psi)$.
\end{proof}

Think of it this way: $Q_N$ is obtained from $\psi$ by moving the two ends of each ``edge'' $g$ to
random nearby points, and a triangle $1,g,gh$ is moved to a random triangle by moving its three
corners independently; so every value of $\delta Q_N$ is an average of values of $\delta\psi$. In
the limit the averaging turns any representative into the harmonic one. Compare
Proposition~\ref{proposition:half}: averaging {\em one} triangle at a time keeps the defect under
control, while joining {\em two} triangles into a pair of pants makes both of their contributions
fit under the defect of $\varphi$, and this is what gives the extra factor of two.

Proposition~\ref{proposition:minimizes} gives another proof that the infimum in Theorem~A is
attained (for countable $G$), without computing it: it is attained by $\psi_\mu$.

\begin{remark}[finitely supported walks]\label{remark:finite_support}
The full support assumption is convenient but not essential. Suppose $G$ is generated by the support
of a symmetric measure $\mu$ with finite first moment for $\varphi$, for instance the uniform
measure on a finite symmetric generating set. Replace $\mu$ by the {\em lazy} measure
$\lambda:=\frac 1 2(\delta_1+\mu)$; a function is $\lambda$-harmonic if and only if it is
$\mu$-harmonic. In the proof of Lemma~\ref{lemma:insertion}, instead of a single letter, insert a
block of $r$ consecutive steps conditioned to multiply to $h$ (or to $1$), where $r$ is chosen so
that this has positive probability. Blocks whose starting positions differ by at least $r$ are
independent, so the variance of the corresponding weight is at most $(2r-1)c^2/m_n$, where
$c^2=\lambda^{*r}(h)^{-1}-1$ (or with $1$ in place of $h$), and the lemma holds with a constant
depending on $h$. The proof of Lemma~\ref{lemma:liouville} works in the same way with disjoint
blocks of length $r$, since $\lambda$-harmonic functions are $\lambda^{*r}$-harmonic. So Theorem~B
holds for such walks as well.
\end{remark}

\section{Negative curvature: pants and ideal triangles}\label{section:geometry}

In this section and the next we discuss Theorem~C, the analogue of Theorem~A for closed
$2$-forms on negatively curved manifolds. We first give the proof sketched in
\cite{Calegari_notes}, with more details, and in \S~\ref{section:extension} we give a second proof
that uses Theorems~A and B in place of the geodesic flow. The standard facts about negatively
curved manifolds that we need are collected, with proofs, in Appendix~\ref{section:appendix}.

\subsection{Setting}\label{subsection:geometry_setting}

Let $M$ be a closed connected Riemannian manifold of dimension at least $2$ with negative
sectional curvature. By compactness the curvature is bounded above by a negative constant, and
after multiplying the metric by a constant (which changes neither the geodesics, as sets, nor the
integral of a $2$-form over a surface) we assume that $K \le -1$. Let $\tM$ be the universal cover
and $G=\pi_1(M)$, acting on $\tM$ by deck transformations. Then $\tM$ is a Hadamard manifold of
curvature $\le -1$, and $G$ acts freely, properly discontinuously and cocompactly by isometries.
Any two points of $\tM$ are joined by a unique geodesic segment, and each $g\ne 1$ in $G$ translates
a unique geodesic line $A_g$, its {\em axis}, whose image in $M$ is the closed geodesic $\gamma_g$ in
the free homotopy class of $g$.

The {\em visual boundary} $\bM$ is the set of asymptote classes of geodesic rays, and
$\cM:=\tM\cup\bM$ is a compact space (with the cone topology). From each point of
$\tM$ there is a unique ray to each point of $\bM$, and any two distinct points of $\bM$
are joined by a geodesic line. A sequence $x_n$ in $\tM$ converges to $\xi \in \bM$ if and
only if $d(p,x_n)\to\infty$ and the direction at $p$ of the segment from $p$ to $x_n$ converges to
the direction of the ray from $p$ to $\xi$; this holds for one $p\in \tM$ if and only if it holds for
every $p$. See \cite{Ballmann} for all of this. We write $\angle_x(y,z)$ for the angle at $x$
between the segments (or rays) from $x$ to $y$ and to $z$.

Let $\omega$ be a closed $2$-form on $M$, and $\tilde\omega$ its lift to $\tM$. Let $K_0$ be the
maximum of the comass of $\omega$, so that $|\int_F \omega|\le K_0\,\area(F)$ for every piecewise
smooth map $F$ of a surface. For $x,y,z \in \tM$ let
$$c(x,y,z):=\int_\Delta \tilde\omega$$
where $\Delta$ is any disk filling the geodesic triangle with vertices $x,y,z$. Since $\tM$ is
contractible, $\tilde{\omega}$ is exact, so by Stokes' theorem $c$ does not depend on the filling;
integrating a primitive around the boundary shows that $c$ is alternating, and that it satisfies
the {\em cocycle identity}
\begin{equation}\label{equation:cocycle}
c(y,z,w)-c(x,z,w)+c(x,y,w)-c(x,y,z)=0.
\end{equation}
It is invariant under deck transformations. The function $c$ extends, as a limit, to triples of
points of $\cM$ in which no point of $\bM$ appears more than once
(Lemma~\ref{lemma:ideal_triangles}); in particular $c(\xi,\eta,\zeta)$, the integral of
$\tilde\omega$ over an ideal triangle, is defined for distinct $\xi,\eta,\zeta\in\bM$, and
$|c|\le\pi K_0$.

{\bf The two constants.} Let $\Did$ be the supremum of $|c(\xi,\eta,\zeta)|$ over triples of
distinct points of $\bM$. Let $D_P$ be the supremum of $|\int_P f^*\omega|$ over
piecewise smooth maps $f$ of an oriented pair of pants $P$ into $M$ whose restriction to each
boundary component parametrizes the closed geodesic in its free homotopy class (or is constant, if
the class is trivial). By Stokes' theorem, $\int_P f^*\omega$ depends only on the conjugacy class
of the homomorphism $f_*$ on fundamental groups: two such maps are homotopic, and during the
homotopy each boundary component sweeps out an annulus with both boundary circles on the same
closed geodesic, which carries zero integral (it lifts to the cover $\tM/\langle g\rangle$, which
retracts onto the geodesic). So $D_P$ is a supremum over pairs $(g,h)\in G\times G$, the images of
two of the boundary components.

{\bf The exact case.} If $\omega=d\theta$, define $\varphi_\theta(g):=\int_{\gamma_g}\theta$ (and
$\varphi_\theta(1)=0$). Since $\gamma_{g^n}$ is $\gamma_g$ traversed $n$ times, $\varphi_\theta$ is
homogeneous; and by Stokes' theorem, if $P$ is a pair of pants as above with boundary components
representing $g$, $h$ and $(gh)^{-1}$, then $\int_P\omega=\varphi_\theta(g)+\varphi_\theta(h)-
\varphi_\theta(gh)$. So $\varphi_\theta$ is a homogeneous quasimorphism with
$D(\varphi_\theta)=D_P$. (That $D_P$ is finite follows from \S~\ref{subsection:spinning}, or from
Lemma~\ref{lemma:Phihat} below.) This is a {\em de Rham quasimorphism} in the sense of Barge--Ghys
\cite{Barge_Ghys_surfaces} (see \cite{Calegari_scl} \S~2.3.1).

\subsection{Spinning: the upper bound}\label{subsection:spinning}

{\bf The upper bound $D_P\le 2\Did$.} This is the statement that a pair of pants with geodesic
boundary ``is'' two ideal triangles. Let $f:P\to M$ be as in the definition of $D_P$. If $f_*$ has
cyclic image, $f$ can be homotoped (keeping the boundary components on their geodesics) into a
single closed geodesic, and the integral is zero. Otherwise cut $P$ along three disjoint arcs, one
joining each pair of boundary components, into two hexagons. Lift each hexagon to $\tM$, and slide
the endpoints of the cutting arcs forward a distance $R$ along the (lifted) boundary geodesics,
compatibly on the two sides of each cut; by Stokes' theorem this does not change the integral.
Each hexagon is the union of a central triangle and three thin triangles, each of which contains
one boundary segment. As $R\to\infty$, the thin triangles have angles close to $\pi$ and their
integrals tend to zero by Lemmas~\ref{lemma:area} and \ref{lemma:angles}, while each central
triangle converges to the ideal triangle spanned by the forward endpoints of its three boundary
axes. These endpoints are distinct by Lemma~\ref{lemma:shared_endpoints}, since any two of the three
boundary elements of a hexagon generate the (non-cyclic) image of $\pi_1(P)$. So
$|\int_P f^*\omega|\le 2\Did$. This is the ``spinning'' construction of \cite{Thurston_notes}
Chapter~8; see Figure~\ref{figure:spinning}, right. A complete proof of this inequality, by a
different route, is given in \S~\ref{section:extension}.

\subsection{Closing: the lower bound}\label{subsection:first_proof_C}

{\bf The lower bound $D_P \ge 2\Did$.} This is the analogue of the random walk proof, and here the
ergodicity of the geodesic flow is used to join triangles. We need a finite triangle that does the
job of an ideal one. By Lemma~\ref{lemma:ideal_triangles}, one may choose a finite triangle whose
value of $c$ is as close as desired to a given ideal value, and whose angles are all as small as
desired: take its vertices far out on three rays from a base point $o$ to distinct ideal points, so
that by Lemma~\ref{lemma:angles} the two sides at each vertex both point nearly back toward $o$
(Figure~\ref{figure:ideal}). (Long sides alone would not guarantee small angles.)

\begin{figure}[htpb]
\centering
\includegraphics[width=0.42\textwidth]{figs/fig_ideal_triangle.pdf}
\caption{An ideal triangle (teal) with vertices $\xi,\eta,\zeta$, and a finite triangle (red) with
vertices $\xi_R,\eta_R,\zeta_R$ at distance $R$ from $o$ on the rays to $\xi$, $\eta$, $\zeta$, drawn
in the Poincar\'e disk. As $R$ grows, the finite triangle fills out the ideal one, and its angles
become small.}
\label{figure:ideal}
\end{figure}

\begin{lemma}[connecting arcs]\label{lemma:connecting}
Let $p,q\in M$, let $v$ and $w$ be unit tangent vectors at $p$ and $q$, and let $\epsilon,T>0$. Then
there is a geodesic arc from $p$ to $q$, of length at least $T$, whose initial velocity is within
$\epsilon$ of $v$ and whose final velocity is within $\epsilon$ of $w$.
\end{lemma}
\begin{proof}[Sketch]
The geodesic flow of a closed negatively curved manifold is ergodic with respect to Liouville
measure (\cite{Anosov}; see Brin's appendix to \cite{Ballmann}). Small neighborhoods of $v$ and $w$
in the unit tangent bundle have positive measure, so by the ergodic theorem some orbit starting near
$v$ passes near $w$ at an arbitrarily large time. This gives a geodesic arc whose endpoints are
near $p$ and $q$ and whose end velocities are near $v$ and $w$. Lift it to $\tM$, and replace it by
the geodesic joining the nearby lifts of $p$ and $q$; by convexity of the distance function, this
changes the end directions by an amount that tends to zero with the displacement of the endpoints.
\end{proof}

\begin{lemma}[straightening]\label{lemma:straightening}
Let $\gamma$ be a closed piecewise geodesic curve in $M$, with exterior turning angles $\tau_i$ at
its corners. If $\sum_i\tau_i<2\pi$ then $\gamma$ is homotopically nontrivial, and it is joined to
the closed geodesic in its free homotopy class by an annulus of area at most $\sum_i\tau_i$.
\end{lemma}
\begin{proof}
Suppose $\gamma$ has $m$ segments. If $\gamma$ were trivial it would lift to a closed geodesic
polygon in $\tM$; triangulating it by diagonals from one vertex gives $m-2$ triangles, whose angles
sum to at most $(m-2)\pi$; but the angles at the $i$th vertex sum to at least $\pi-\tau_i$, so
$\sum_i(\pi-\tau_i)\le(m-2)\pi$, i.e.\ $\sum_i\tau_i \ge 2\pi$. (If $m\le 2$ this is clear,
since geodesic segments in $\tM$ are unique.) Otherwise lift $\gamma$ to a
periodic broken line in $\tM$, invariant under a deck transformation $t$, and place $m$ points per
period on the axis of $t$. Triangulate the strip between the broken line and the axis as in
Figure~\ref{figure:annulus}, by $2m$ geodesic triangles per period. By Lemma~\ref{lemma:area}
their total area is at most $2m\pi$ minus their total angle; the angles at each point of the
axis add up to at least $\pi$, and those at the $i$th corner of the broken line to at least
$\pi-\tau_i$. So the area is at most $\sum_i\tau_i$.
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm]
\foreach \i/\y in {0/1.46,1/1.78,2/1.36,3/1.58,4/1.46}{
\coordinate (u\i) at (\i,\y);\coordinate (d\i) at (\i,0);}
\foreach \i/\j in {0/1,1/2,2/3,3/4}{
\fill[teal!8] (d\i)--(u\i)--(u\j)--cycle;
\draw[teal!70!black] (d\i)--(u\i) (d\i)--(u\j);
\draw[black,thick] (d\i)--(d\j);\draw[red!65!black,thick] (u\i)--(u\j);}
\draw[teal!70!black] (d4)--(u4);
\foreach \i in {0,...,4}{\fill (d\i)circle(1.5pt);\fill[red!65!black] (u\i)circle(1.5pt);}
\node[left] at (u0){\small broken geodesic};\node[left] at(d0){\small axis};
\node[right] at(4,.73){\small identify ends};
\draw[dashed] (u1)--(2,2.10);\node[red!65!black] at(1.65,1.77){$\tau$};
\end{tikzpicture}
\caption{One period of the annulus in the proof of Lemma~\ref{lemma:straightening}. The lower
edge lies on the axis; the upper edge is the broken geodesic. Each lower vertex sees a total angle
at least $\pi$, and the upper vertex with turning $\tau$ sees at least $\pi-\tau$.}
\label{figure:annulus}
\end{figure}

\begin{proof}[Proof of the lower bound]
Let $\epsilon,\delta>0$. Choose distinct ideal points with $c(\xi,\eta,\zeta)>\Did-\epsilon$
(reordering them if necessary), and then, as explained above, a finite triangle $\Delta$ with
vertices $v_1,v_2,v_3$ in this order, with $c(\Delta)>\Did-\epsilon$ and all angles less than
$\delta$. At each vertex the two sides of $\Delta$ leave in nearly the same direction; let $u_i$ be
the direction at $v_i$ of one of them.

Now copy Figure~\ref{figure:closing}. Take two copies $A$ and $B$ of $\Delta$, both mapped to $M$
preserving orientation, and join them by three bands, mapped to geodesic arcs from
Lemma~\ref{lemma:connecting}: one from (the image of) $v_1$ in $A$ to $v_1$ in $B$, one from $v_3$
in $A$ to $v_2$ in $B$, and one from $v_2$ in $A$ to $v_3$ in $B$. Choose each arc so that it leaves
its initial corner $v_i$ with velocity within $\delta$ of $-u_i$, and arrives at its final corner
$v_j$ with velocity within $\delta$ of $u_j$. The result is a map of a pair of pants $P_0$, and
since the bands map to arcs, $\int_{P_0}\omega=2c(\Delta)$. Each boundary component of $P_0$ is a
closed broken geodesic with four corners, at each of which the turning angle is at most $2\delta$.
By Lemma~\ref{lemma:straightening}, attaching three annuli of total area at most $24\delta$ gives a
pair of pants $P$ with geodesic boundary, and
$$\int_P\omega\ge 2c(\Delta)-24K_0\delta > 2\Did-2\epsilon-24K_0\delta.$$
Since $\epsilon$ and $\delta$ were arbitrary, $D_P\ge 2\Did$.
\end{proof}

The way the corners are joined matters. The two copies of $\Delta$ must have the {\em same}
orientation in $P_0$, so that their integrals add. To obtain a pair of pants directly, the cyclic
orders of the attaching corners on the two disks must be opposite; this is why one band joins a
vertex of $\Delta$ to itself, and the other two join the remaining vertices crosswise. If instead
each vertex of $A$ is joined to the same vertex of $B$, as in the sketch in \cite{Calegari_notes},
one gets a torus $T$ with one boundary component. That works equally well. After straightening its
boundary as above, cut $T$ along a nonseparating simple closed curve $\gamma$, and attach to the two
resulting copies of $\gamma$ the two ends of a copy of an annulus joining $\gamma$ to the closed
geodesic in its free homotopy class (or to a point, if $\gamma$ is trivial in $\pi_1(M)$). The two
copies of the annulus have opposite orientations, so their integrals cancel, and the result is a
pair of pants with geodesic boundary and the same integral as $T$. So $|\int_T\omega|\le D_P$ in
this case too.

\section{A second proof of Theorem C, by a central extension}\label{section:extension}

In this section we deduce Theorem~C, for every closed $2$-form $\omega$, from Theorems~A and B.
We use the geometric lemmas of Appendix~\ref{section:appendix}, but neither the ergodicity of the
geodesic flow nor the straightening lemma. The idea is that if $\omega$ is not exact, there is no
homogeneous quasimorphism on $G$ to which Theorem~A could be applied; but there is one on a central
extension of $G$, built from the integrals of $\omega$ over triangles. We keep the notation of
\S~\ref{subsection:geometry_setting}, and fix a base point $o\in \tM$.

\subsection{The extension}

For $g,h\in G$ let
$$C(g,h):=c(o,go,gho).$$
This is the integral of $\tilde\omega$ that separates the broken path from $o$ through $go$ to $gho$
from the direct segment; see Figure~\ref{figure:extension}. The cocycle identity applied to the
four points $o,go,gho,ghko$, together with deck invariance, gives
$$C(g,h)+C(gh,k)=C(h,k)+C(g,hk),$$
and $C(1,g)=C(g,1)=C(g,g^{-1})=0$, $|C|\le \pi K_0$. Let $L\subset\R$ be the additive subgroup
generated by all the values $C(g,h)$; it is countable. On $\Ghat:=G\times L$ define
$$(g,r)(h,s):=(gh,\,r+s-C(g,h)).$$
The identity for $C$ is exactly associativity; the identity element is $(1,0)$, inverses are
$(g,r)^{-1}=(g^{-1},-r)$, and $\lbrace 1 \rbrace\times L$ is central. So $\Ghat$ is a countable
central extension of $G$. The function $q(g,r):=r$ satisfies
$$q(A)+q(B)-q(AB)=C(g,h) \quad\text{for } A=(g,r),\; B=(h,s);$$
so $q$ is a quasimorphism on $\Ghat$ whose coboundary is (the pullback of) the cocycle $C$. In
this sense the extension ``integrates'' the form $\omega$ along broken paths.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\coordinate (O) at (0,0);\coordinate (G) at (3.6,0);\coordinate (H) at (2.5,2.1);
\fill[teal!12] (O)--(G)--(H)--cycle;
\draw[edge] (O)--(G); \draw[edge] (G)--(H); \draw[cuff] (O)--(H);
\foreach \p in {O,G,H} \fill (\p) circle (1.5pt);
\node[below left] at (O) {$o$}; \node[below right] at (G) {$go$}; \node[above] at (H) {$gho$};
\node at (2.05,.65) {$C(g,h)$};
\end{scope}
\begin{scope}[shift={(5.6,0)}]
\coordinate (O) at (0,0);\coordinate (G) at (3.6,0);\coordinate (X) at (.6,1.9);\coordinate (Y) at (3.0,2.0);
\fill[red!8] (O)--(X)--(Y)--(G)--cycle;
\draw[edge] (O)--(X); \draw[edge] (X)--(Y); \draw[edge] (Y)--(G); \draw[cuff] (O)--(G);
\draw[dashed,gray] (O)--(Y);
\foreach \p in {O,G,X,Y} \fill (\p) circle (1.5pt);
\node[below left] at (O) {$o$}; \node[below right] at (G) {$go$};
\node[above left] at (X) {$x$}; \node[above right] at (Y) {$gy$};
\node at (1.8,.75) {$J_g(x,y)$};
\end{scope}
\end{tikzpicture}
\caption{The cocycle $C(g,h)$ is the integral of $\tilde\omega$ over the triangle $o,go,gho$.
The quadrilateral $J_g(x,y)$ (with vertices $o$, $x$, $gy$, $go$) is a ``detour'' of the segment
from $o$ to $go$ through two other points.}
\label{figure:extension}
\end{figure}

\subsection{Detours}

For $g\in G$ and $x,y\in\cM$ (with $x \ne gy$ if both are ideal) let
$$J_g(x,y):=c(o,x,gy)+c(o,gy,go),$$
the integral of $\tilde\omega$ over the quadrilateral with vertices $o,x,gy,go$
(Figure~\ref{figure:extension}). Then $|J_g|\le 2\pi K_0$, and translating and reversing the
quadrilateral shows $J_{g^{-1}}(y,x)=-J_g(x,y)$. The key identity is: if $ghk=1$, then
\begin{equation}\label{equation:detour}
C(g,h)+J_g(x,y)+J_h(y,z)+J_k(z,x)=c(x,\,gy,\,ghz).
\end{equation}
To see this, start with the triangle $o,go,gho$, and add the quadrilateral for $J_g(x,y)$, the
translate by $g$ of the quadrilateral for $J_h(y,z)$, and the translate by $gh$ of the
quadrilateral for $J_k(z,x)$ (recall $ghk=1$). The sides of the triangle cancel against sides of
the quadrilaterals, the ``spokes'' to $x$, $gy$ and $ghz$ cancel in pairs, and what remains is the
boundary of the triangle $x,gy,ghz$. Since $\tilde\omega$ is exact on $\tM$, equality of boundaries
implies equality of integrals; for ideal points, pass to the limit using
Lemma~\ref{lemma:ideal_triangles}.

For $g\ne 1$ let $d(g):=J_g(z,z)$ for a point $z$ on the axis $A_g$, and let $d(1):=0$. This does
not depend on the choice of $z$: moving $z$ to another point $z'$ of the axis changes $J_g$ by
the integrals over the triangles $o,z,z'$ and $go,gz,gz'$, which cancel by deck invariance, and
over a degenerate quadrilateral lying in the axis.

\subsection{A homogeneous quasimorphism on the extension}

Define $\Phihat:\Ghat\to\R$ by
$$\Phihat(g,r):=r+d(g).$$

\begin{lemma}\label{lemma:Phihat}
$\Phihat$ is a homogeneous quasimorphism on $\Ghat$, and $D(\Phihat)=D_P$.
\end{lemma}
\begin{proof}
It is a quasimorphism since $q$ is one and $d$ is bounded. Let $g,h$ lie in a common cyclic
subgroup of $G$, and put $k=(gh)^{-1}$. Taking $x=y=z$ on the common axis in
(\ref{equation:detour}), the triangle on the right is degenerate, and since $d(k)=-d(gh)$ we get
$C(g,h)+d(g)+d(h)-d(gh)=0$. So $\Phihat$ restricts to a homomorphism on the preimage of every
cyclic subgroup of $G$; in particular it is homogeneous.

If $A_1,A_2,A_3\in\Ghat$ have product $1$ and projections $g,h,k$, the group law gives
$q(A_1)+q(A_2)+q(A_3)=C(g,h)$, so
$$\Phihat(A_1)+\Phihat(A_2)+\Phihat(A_3)=C(g,h)+d(g)+d(h)+d(k).$$
We claim that the right hand side is the integral of $\omega$ over a pair of pants with geodesic
boundary representing $g,h,k$. Choose points $z_g,z_h,z_k$ on the axes (or equal to $o$ for trivial
elements), and consider the closed polygon in $\tM$ with the nine vertices
$$o,\; z_g,\; gz_g,\; go,\; gz_h,\; ghz_h,\; gho,\; ghz_k,\; z_k$$
(note $ghkz_k=z_k$ and $ghko=o$). Fill it by a disk. As in the proof of (\ref{equation:detour}),
its integral is $C(g,h)+J_g(z_g,z_g)+J_h(z_h,z_h)+J_k(z_k,z_k)$. In $M$, the sides $[o,z_g]$ and
$[go,gz_g]$ project to the same arc, traversed in opposite directions, and likewise for the other
two pairs of ``spokes''; gluing them, the disk becomes a pair of pants whose boundary components
are the projections of the segments $[z_g,gz_g]$, $[gz_h,ghz_h]$ and $[ghz_k,z_k]$, i.e.\ the
closed geodesics of $g,h,k$ (Figure~\ref{figure:spokes}). Conversely, the integral over any pair of
pants with geodesic boundary depends only on the classes of its boundary components, as explained
in \S~\ref{subsection:geometry_setting}, and every product-one triple in $G$ lifts to $\Ghat$. Hence
$D(\Phihat)=D_P$.
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1.62cm,y=1.2cm]
\coordinate(O)at(0,0);\coordinate(P)at(3.9,0);\coordinate(Q)at(1.95,1.65);
\fill[teal!13] (O)--(P)--(Q)--cycle;
\foreach \a/\b/\u/\v/\lab in {O/P/{(.4,-.63)}/{(3.5,-.63)}/g,P/Q/{(4.35,.53)}/{(2.45,2.03)}/h,Q/O/{(1.43,2.03)}/{(-.45,.53)}/k}{
\fill[red!7] (\a)--\u--\v--(\b)--cycle;
\draw[teal!70!black,dashed] (\a)--\u (\b)--\v;
\draw[cuff] \u--\v;
\draw[black,dir] (\a)--(\b);}
\node at (1.95,.53){\small $C(g,h)$};
\node at (1.95,-.33){\small $d(g)$};
\node[below] at (1.95,-.65){$g$};\node[above right] at(3.4,1.28){$h$};\node[above left] at(.49,1.28){$k$};
\node at(-.49,-.02){$o$};\node at(4.41,-.02){$go$};\node at(1.95,2.20){$gho$};
\foreach \v in {O,P,Q}{\fill(\v)circle(1.35pt);}
\end{tikzpicture}
\caption{Cutting a pair of pants along three spokes from an interior point gives a disk, which lifts
to a nine-sided polygon in $\tM$. Its integral is the sum of the central triangle $C(g,h)$ and three
detours. The two dashed spokes next to each boundary segment (red) project to the same arc in $M$.}
\label{figure:spokes}
\end{figure}

When $\omega=d\theta$ is exact, $\Phihat$ is nothing new: if $i(g)$ denotes the integral of
$\tilde\theta$ over the segment from $o$ to $go$, then $C(g,h)=i(g)+i(h)-i(gh)$, the map
$(g,r)\to r-i(g)$ is a homomorphism, and $d(g)=\varphi_\theta(g)-i(g)$; so $\Phihat$ is the
pullback of $\varphi_\theta$ plus a homomorphism.

\subsection{Stationary measures}

Choose a symmetric probability measure $\hat\mu$ on $\Ghat$ with full support and finite first
moment for $\Phihat$, as in \S~\ref{section:proof_II}, and let $\mu$ be its projection to $G$; it is
symmetric with full support. A probability measure $\nu$ on $\bM$ is {\em $\mu$-stationary}
if $\nu=\sum_s\mu(s)\,s_*\nu$; in other words, if $\xi$ has law $\nu$ and $Z$ is an independent
$\mu$-random element, then $Z\xi$ also has law $\nu$.

\begin{lemma}\label{lemma:stationary}
Let $\mu$ be a probability measure on $G$ with full support. Then there is a $\mu$-stationary
measure $\nu$ on $\bM$, and every such measure has no atoms.
\end{lemma}
\begin{proof}
The operator $\nu\to\sum_s\mu(s)s_*\nu$ is continuous in the weak topology on the compact space
of probability measures on $\bM$, so any limit point of the Ces\`aro averages of the
images of a given measure is stationary. Suppose a stationary $\nu$ has an atom, and let $\xi$ be an
atom of the largest mass $m$. Then $m=\nu(\xi)=\sum_s\mu(s)\nu(s^{-1}\xi)$, and since every $\mu(s)$
is positive, every $s^{-1}\xi$ has mass $m$. So the orbit of $\xi$ is finite, and its stabilizer
$H$ has finite index in $G$. Every nontrivial element of $H$ fixes $\xi$, so its axis ends at
$\xi$, and by Lemma~\ref{lemma:shared_endpoints} any two elements of $H$ generate a cyclic group;
so all nontrivial elements of $H$ have the same axis $A$. But then the distance to $A$ is an
$H$-invariant function on $\tM$ that is unbounded, contradicting cocompactness of $H$.
\end{proof}

\subsection{The harmonic representative as an average of ideal triangles}

Let $\xi,\eta,\zeta$ be independent random points of $\bM$ with law $\nu$. They are almost
surely distinct, and more generally, for fixed $u,v,w\in G$ the points $u\xi,v\eta,w\zeta$ are
almost surely distinct, because $\nu$ has no atoms. By Lemma~\ref{lemma:ideal_triangles}, each of
the two terms of $J_g(x,y)$ is continuous in the ideal points $x,y$ (the other vertices being fixed),
so $J_g$ is continuous, and in particular measurable, on the pairs of ideal points with $x\ne gy$.
Define
$$\phat(g,r):=r+\E\,J_g(\xi,\eta).$$
For a triple $U,V,W$ in $\Ghat$ let $\Omega(U,V,W):=\phat(U^{-1}V)+\phat(V^{-1}W)+\phat(W^{-1}U)$;
note that $\Omega(1,A,AB)=\phat(A)+\phat(B)-\phat(AB)$ once we know $\phat$ is antisymmetric.

\begin{proposition}[averaging formula]\label{proposition:averaging}
The function $\phat$ is the harmonic representative of $\Phihat$ for $\hat\mu$, i.e.\
$\phat=\psi_{\hat\mu}$ in the notation of Theorem~B. Moreover, if $U,V,W\in\Ghat$ have projections
$u,v,w\in G$, then
\begin{equation}\label{equation:averaging}
\Omega(U,V,W)=\E\, c(u\xi,\,v\eta,\,w\zeta).
\end{equation}
\end{proposition}

In other words, the defect of the harmonic representative on a triangle with vertices $U,V,W$ is
the average of $\omega$ over the ideal triangle obtained by replacing each vertex by an independent
random point at infinity, ``seen from'' that vertex (Figure~\ref{figure:averaging}).

\begin{figure}[htpb]
\centering
\includegraphics[width=0.42\textwidth]{figs/fig_averaging.pdf}
\caption{The averaging formula (\ref{equation:averaging}). The vertices $uo,vo,wo$ of a triangle
(black) are replaced by independent random points $u\xi$, $v\eta$, $w\zeta$ at infinity, each
distributed according to $\nu$ translated by $u$, $v$ or $w$; the grey rays and the ticks on the
circle are samples. The defect of $\phat$ on the triangle is the average of the integral of
$\tilde\omega$ over the random ideal triangle (teal).}
\label{figure:averaging}
\end{figure}

\begin{proof}
Antisymmetry follows from $J_{g^{-1}}(\eta,\xi)=-J_g(\xi,\eta)$ and the fact that $(\eta,\xi)$
has the same law as $(\xi,\eta)$; and $|\phat-\Phihat|\le 4\pi K_0$. If $A_1,A_2,A_3\in\Ghat$ have
product $1$ and projections $g,h,k$, then since the pairs $(\xi,\eta)$, $(\eta,\zeta)$,
$(\zeta,\xi)$ all have the same law, (\ref{equation:detour}) gives
$$\phat(A_1)+\phat(A_2)+\phat(A_3)=C(g,h)+\E\bigl(J_g(\xi,\eta)+J_h(\eta,\zeta)+J_k(\zeta,\xi)\bigr)
=\E\,c(\xi,g\eta,gh\zeta).$$
Applying this to $A_1=U^{-1}V$, $A_2=V^{-1}W$, $A_3=W^{-1}U$, whose projections are $u^{-1}v$,
$v^{-1}w$ and $w^{-1}u$, and translating the triangle by $u$, gives (\ref{equation:averaging}).

Now take $U=1$, $V=A$ and $W=A\hat Z$ where $\hat Z$ is an independent $\hat\mu$-random element
with projection $z$, and let $g$ be the projection of $A$. Since $\nu$ is stationary, $z\zeta$ has
law $\nu$ and is independent of $\xi$ and $\eta$; so the right hand side of
(\ref{equation:averaging}), averaged over $\hat Z$, is $\E\,c(\xi,g\eta,g\zeta')$ for independent
$\xi,\eta,\zeta'$ of law $\nu$, which vanishes because exchanging $\eta$ and $\zeta'$ changes its
sign. The left hand side averages to $\phat(A)+\E\,\phat(\hat Z)-\E\,\phat(A\hat Z)$, and
$\E\,\phat(\hat Z)=0$ by symmetry. So $\phat$ is right (and hence left) $\hat\mu$-harmonic. By
Corollary~\ref{corollary:unique}, $\phat=\psi_{\hat\mu}$.
\end{proof}

\subsection{Concentrating the vertices}

An average of integrals over ideal triangles can be smaller than the largest of them; but in
(\ref{equation:averaging}) the three group elements can be chosen independently, and each can push
its random point toward any prescribed point at infinity.

\begin{lemma}\label{lemma:concentrate}
For every $\alpha\in\bM$ there are $a_n\in G$ such that $a_n\xi\to\alpha$ for $\nu$-almost
every $\xi$.
\end{lemma}
\begin{proof}
By cocompactness there are $a_n$ with $a_no$ within bounded distance of the point at distance $n$
on the ray from $o$ to $\alpha$; so $a_no\to\alpha$. Passing to a subsequence, $a_n^{-1}o$ converges
to some $\alpha'\in\bM$. Let $\xi\ne\alpha'$. Then the angle at $o$ between $a_n^{-1}o$ and
$\xi$ is bounded below for large $n$, so by Lemma~\ref{lemma:angles} (applied with the far point
$a_n^{-1}o$, and in the limit along the ray to $\xi$) the angle $\angle_{a_n^{-1}o}(o,\xi)$ tends to
$0$. Translating by $a_n$, the angle at $o$ between $a_no$ and $a_n\xi$ tends to $0$, so
$a_n\xi\to\alpha$. Since $\nu$ has no atoms, $\nu(\alpha')=0$.
\end{proof}

\begin{proof}[Second proof of Theorem~C]
By Proposition~\ref{proposition:averaging} and Lemma~\ref{lemma:ideal_triangles},
$|\Omega(U,V,W)| \le \Did$ for all $U,V,W$, so $D(\phat)\le\Did$. Conversely, given distinct
$\alpha,\beta,\gamma\in\bM$, choose $u_n,v_n,w_n\in G$ as in Lemma~\ref{lemma:concentrate}
for $\alpha,\beta,\gamma$ respectively, and lifts $U_n,V_n,W_n$ to $\Ghat$. By the continuity of $c$
at $(\alpha,\beta,\gamma)$ and dominated convergence,
$\Omega(U_n,V_n,W_n)=\E\,c(u_n\xi,v_n\eta,w_n\zeta)\to c(\alpha,\beta,\gamma)$. So
$D(\phat)\ge\Did$, and $D(\phat)=\Did$. Finally, by Lemma~\ref{lemma:Phihat}, Theorem~B and
Proposition~\ref{proposition:averaging},
\[D_P=D(\Phihat)=2D(\psi_{\hat\mu})=2D(\phat)=2\Did. \qedhere\]
\end{proof}

The first equality comes from cutting a pair of pants along spokes; the second is the Half-Defect
Theorem, in the form of Theorem~B; and the last comes from concentrating the three random vertices
independently. In other words: the geometry tells us what the two sides of the equation are, and
the random walk does the closing up.

\subsection{The exact case}

When $\omega=d\theta$ we can work on $G$ itself, and the harmonic representative of the de Rham
quasimorphism $\varphi_\theta$ has a simple formula. Let $\tilde\theta$ be the lift of $\theta$
to $\tM$, and for points $p,q\in\tM$ write $\int_p^q\tilde\theta$ for the integral of
$\tilde\theta$ along the segment from $p$ to $q$.

\begin{proposition}\label{proposition:exact_formula}
Let $\mu$ be a symmetric probability measure on $G$ with full support and finite first moment for
$\varphi_\theta$, let $\nu$ be a $\mu$-stationary measure on $\bM$, and let $x_R$ and $y_R$ be
the points at distance $R$ from $o$ on the rays to independent random points $\xi,\eta$ of law
$\nu$. Then the harmonic representative of $\varphi_\theta$ is
$$\psi_\mu(g)=\lim_{R\to\infty}\E \int_{x_R}^{gy_R}\tilde\theta.$$
\end{proposition}
\begin{proof}
Let $i(g):=\int_o^{go}\tilde\theta$. Repeating the argument of
Proposition~\ref{proposition:averaging} on $G$, with $C(g,h)=i(g)+i(h)-i(gh)$ and $i(g)$ in place
of $r$, shows that $p(g):=i(g)+\E\,J_g(\xi,\eta)$ is antisymmetric, $\mu$-harmonic, and at bounded
distance from $\varphi_\theta$ (as $d(g)=\varphi_\theta(g)-i(g)$); so $p=\psi_\mu$. By
Lemma~\ref{lemma:ideal_triangles} and dominated convergence,
$p(g)=\lim_R\bigl(i(g)+\E\,J_g(x_R,y_R)\bigr)$, and by Stokes' theorem
$$i(g)+J_g(x_R,y_R)=\int_o^{x_R}\tilde\theta+\int_{x_R}^{gy_R}\tilde\theta
+\int_{gy_R}^{go}\tilde\theta.$$
The expectations of the first and last terms cancel, since
$\int_{gy_R}^{go}\tilde\theta=\int_{y_R}^{o}\tilde\theta=-\int_o^{y_R}\tilde\theta$ and $x_R$,
$y_R$ have the same law.
\end{proof}

\begin{figure}[htpb]
\centering
\includegraphics[width=0.5\textwidth]{figs/fig_detour.pdf}
\caption{The harmonic representative in the exact case: average the integral of $\theta$ along the
red segment from $x_R$ to $gy_R$. Here $x_R$ and $y_R$ are the points at distance $R$ from $o$
towards independent random points $\xi$ and $\eta$ at infinity ($y_R$ and $\eta$ in grey), so
$gy_R$ lies towards $g\eta$. The teal segments are the spokes from $o$ to $x_R$ and from $gy_R$ to
$go$, whose integrals cancel on average, and the dotted segment from $o$ to $go$ carries $i(g)$.
Compare $\varphi_\theta(g)$, which integrates $\theta$ along the axis of $g$ (grey line), from a
point $z$ to $gz$ (black).}
\label{figure:detour}
\end{figure}

Compare this with $\varphi_\theta(g)=\int_z^{gz}\tilde\theta$ for $z$ on the axis of $g$
(Figure~\ref{figure:detour}): the homogeneous quasimorphism integrates $\theta$ along the axis, from
a point to its translate, while the harmonic representative integrates $\theta$ from a random point
far away to the translate of an {\em independent} random point far away. Because the two endpoints
are independent, the defect of $\psi_\mu$ on a triangle becomes an average over ideal triangles
(Proposition~\ref{proposition:averaging}), rather than a value on a pair of pants.

\section{The dictionary}\label{section:dictionary}

The random walk proof and the geometric proof of the lower bound in Theorem~C
(\S~\ref{subsection:first_proof_C}) follow the same plan: choose a nearly extremal triangle, take
two copies of it, join their corners by three long paths, and show that the long paths contribute
nothing. The comparison is simplest when $\omega=d\theta$, so that there is an honest homogeneous
quasimorphism $\varphi_\theta$ on $G$, and Proposition~\ref{proposition:exact_formula} links the
two columns; for a general closed form the same comparison holds on the central extension of
\S~\ref{section:extension}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{0.17\textwidth}p{0.37\textwidth}p{0.37\textwidth}}
\toprule
 & {\bf geodesic closing} (Theorem~C) & {\bf random closing} (third proof) \\
\midrule
closed loop & integrate $\theta$ along the closed geodesic & evaluate $\varphi$ on the conjugacy class \\
triangle & integrate $\omega$ over an ideal triangle & sum the harmonic values $\psi_\mu$ along the three sides \\
target & two copies of an ideal triangle with integral near $\Did$ & two copies of a triangle $1,g,gh$ with $\delta\psi_\mu$ near $D(\psi_\mu)$ \\
connections & three long geodesic arcs with prescribed end directions & three independent random walks of independent uniform lengths \\
ergodicity & a typical geodesic visits both prescribed open sets in the unit tangent bundle & the frequency of a prescribed letter in a typical long word is its probability \\
error control & the area swept in straightening is at most the total turning & the change in the mean of a bounded observer is at most its supremum times a frequency error \\
the factor $2$ & the two triangles contribute twice the triangle integral; the bands have zero area & each boundary component contributes the values on two sides; each triangle is counted once \\
conclusion & $D_P=2\Did$ & $D(\varphi)=2D(\psi_\mu)$ \\
\bottomrule
\end{tabular}
\end{center}

{\bf Where did the ergodicity go in the surface proof?} To close up a {\em given} triangle into a
pair of pants, one has to control what happens along the connecting paths. In the geometric
argument this control comes from the directions at the two ends of each arc; in the random walk
proof it comes from the fact that a bounded observer loses track of a single inserted letter. Both
arguments begin by choosing the triangle.

The surface proof never chooses a triangle. A failed system of inequalities produces a whole list of
triangles at once, together with the data needed to match up their sides, and all that remains is to
count bands and cut the resulting surface into pants. The cancellation in the certificate has already
supplied the gluing that the two dynamical arguments must arrange by hand.

\section{Questions}\label{section:questions}

\begin{question}
Let $\varphi$ be a homogeneous quasimorphism on a free group with rational values, for instance a
homogenized counting quasimorphism. Is there a minimizer for Theorem~A with rational values? Is
there one which is computable in some reasonable sense, for instance determined by a finite
automaton reading reduced words?
\end{question}

The surface proof shows that every finite subsystem of the inequalities (\ref{T}) and (\ref{S}) has
a solution; when $\varphi$ takes rational values the subsystem has rational coefficients, and so it
has a rational solution. The difficulty is in passing to the limit. For the
quasimorphisms of Rolli \cite{Rolli_free} and for split quasimorphisms \cite{Rolli_split} the
minimizers are explicit combinatorial functions. The harmonic representative of Theorem~B is
explicit, but it is defined by a limit, and it is not clear when its values are rational.

\begin{question}
The minimizers in Theorem~A form a compact convex set (in the topology of pointwise convergence).
What does this set look like? For which $\varphi$ does it contain a unique antisymmetric function?
How large is the subset of harmonic representatives $\psi_\mu$, as $\mu$ varies?
\end{question}

\appendix

\section{Some negative curvature geometry}\label{section:appendix}

We collect here the facts about the Hadamard manifold $\tM$ of curvature $\le -1$ that are used in
\S\S~\ref{section:geometry}--\ref{section:extension}, with the notation of
\S~\ref{subsection:geometry_setting}. They are standard, but we include proofs to keep the paper
self-contained.

\begin{lemma}[area of triangles]\label{lemma:area}
A geodesic triangle in $\tM$ with angles $\alpha,\beta,\gamma$ has a filling of area at most
$\pi-\alpha-\beta-\gamma$. In particular $|c(x,y,z)| \le K_0(\pi-\alpha-\beta-\gamma)\le \pi K_0$.
\end{lemma}

This is the Gauss--Bonnet theorem for the geodesic cone on the triangle
(Figure~\ref{figure:ruled}), which (being ruled) has intrinsic curvature at most the ambient
curvature, so at most $-1$. Here is a direct proof.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\fill[teal!8] (0,0)--(4,.05)--(3.1,2)--cycle;
\foreach \t in {0,.17,.34,.51,.68,.85,1}{\draw[teal!65] (0,0)--($(4,.05)!\t!(3.1,2)$);}
\draw[black,thick] (0,0)--(4,.05)--(3.1,2)--cycle;
\node[left]at(0,0){$A$};\node[below right]at(4,.05){$B$};\node[above]at(3.1,2){$C$};
\end{tikzpicture}
\caption{The geodesic cone from $A$ on the side $BC$ fills the triangle.}
\label{figure:ruled}
\end{figure}

\begin{proof}
Let the vertices be $A,B,C$ with angles $\alpha,\beta,\gamma$, and parametrize the side $BC$ by
arclength $s \in [0,\ell]$, writing its points as $\exp_A(L(s)v(s))$ with $v(s)$ a unit vector at $A$.
The cone $F(r,s):=\exp_A(rv(s))$, $0 \le r \le L(s)$, fills the triangle. For fixed $s$, $J:=\partial_s
F$ is a Jacobi field along the geodesic $r\to F(r,s)$, perpendicular to it, with $J(0)=0$ and
$|J'(0)|=|v'(s)|$. Let $j:=|J|$, so that the area of the cone is $\int\!\!\int j\,dr\,ds$. Where $j>0$
the Jacobi equation and the Cauchy--Schwarz inequality give $jj''=|J'|^2-(j')^2-\langle
R(J,\partial_r)\partial_r,J\rangle \ge j^2$, since the curvature is at most $-1$. Hence $j''\ge j$,
and $\int_0^{L(s)} j\,dr \le j'(L(s),s)-|v'(s)|$. Now $\int_0^\ell |v'(s)|\,ds$ is the length of a
path on the unit sphere at $A$ between the directions of $AB$ and $AC$, so it is at least $\alpha$.
On the other hand, in the coordinates $(r,s)$ the metric is $dr^2+j^2ds^2$, and if $\vartheta(s)$
is the angle at the point $s$ of $BC$ from $\partial_r$ to the unit tangent of $BC$, then since $BC$
is a geodesic the formula for geodesic curvature gives $\vartheta'(s)=-j'(L(s),s)$. Since
$\vartheta(0)=\pi-\beta$ and $\vartheta(\ell)=\gamma$, we get $\int_0^\ell j'(L(s),s)\,ds=
\pi-\beta-\gamma$, and the lemma follows.
\end{proof}

In particular, a triangle with one angle at least $\pi-\delta$ carries an integral of at most
$K_0\delta$, no matter how long its sides are.

\begin{lemma}[angles seen from far away]\label{lemma:angles}
For every $\alpha_0>0$ and $S \ge 1$ there is a constant $C$ such that the following holds. Let
$o,x,y\in \tM$ with $r:=d(o,x)\ge C$, and suppose that either $d(o,y)\le S$, or $\angle_o(x,y) \ge
\alpha_0$. Then $1-\cos \angle_x(o,y) \le C/r$.
\end{lemma}

Informally: seen from a point $x$ far from $o$, everything that is not near the direction of
$x$ (as seen from $o$) lies nearly in the direction of $o$.

\begin{proof}
Let $s:=d(o,y)$ and $l:=d(x,y)$. Since $\tM$ is a CAT($0$) space, $\angle_x(o,y)$ is at most the
corresponding angle of a Euclidean triangle with side lengths $r,s,l$, so
$$1-\cos\angle_x(o,y) \le 1-\frac {r^2+l^2-s^2}{2rl} = \frac {s^2-(l-r)^2}{2rl}.$$
If $s\le S$ then $l \ge r-S$, so the right hand side is at most $S^2/(2r(r-S))$. Otherwise
$s>S\ge 1$ and $\angle_o(x,y)\ge\alpha_0$, and comparison with the hyperbolic plane (since $\tM$ is
CAT($-1$)) gives $\cosh l \ge \cosh(r-s)+(1-\cos\alpha_0)\sinh r\sinh s$, whence $l\ge r+s-C_1$
for a constant $C_1$ depending only on $\alpha_0$. Then $0\le s-(l-r) \le C_1$ and $l\ge s$ once
$r \ge C_1$, so the right hand side is at most $C_1(s+(l-r))/(2rl)\le C_1/r$.
\end{proof}

\begin{lemma}[ideal triangles]\label{lemma:ideal_triangles}
Let $(x,y,z)$ be a triple of points of $\cM$ in which no point of $\bM$ appears more
than once. Let $x_n\to x$, $y_n\to y$, $z_n\to z$ be sequences in $\tM$, where we require $x_n=x$
for all $n$ if $x \in \tM$, and likewise for $y$ and $z$. Then $c(x_n,y_n,z_n)$ converges, and the
limit $c(x,y,z)$ does not depend on the sequences. The extended function is alternating,
deck-invariant, bounded by $\pi K_0$, and satisfies the cocycle identity (\ref{equation:cocycle})
whenever all four of its terms are defined. Moreover it is continuous in the ideal vertices when the
finite vertices are held fixed: for each choice of which of $x,y,z$ lie in $\tM$, and of their
values, it is a continuous function of the remaining (ideal) vertices, on the set where these are
distinct. In particular it is continuous on the set of triples of distinct points of $\bM$.
\end{lemma}
\begin{proof}
Fix a base point $o$. For $\xi\in\bM$ and $R>0$ let $\xi_R$ be the point at distance $R$
from $o$ on the ray from $o$ to $\xi$; for $\xi \in \tM$ let $\xi_R:=\xi$. The basic move is to
replace one vertex at a time: by the cocycle identity, for $x,x',y,z \in \tM$,
\begin{equation}\label{equation:move_vertex}
c(x',y,z)-c(x,y,z)=c(x,x',y)-c(x,x',z).
\end{equation}

Suppose $x=\xi$ is ideal, and let $w$ range over a set of points of $\tM$ each of which is either
within distance $S$ of $o$, or makes an angle at least $\alpha_0$ with $\xi$ as seen from $o$.
Consider a triangle $(\xi_R,x',w)$ with $x'\in \tM$ near $\xi$. Its angle at $\xi_R$ is at least
$\angle_{\xi_R}(o,x')-\angle_{\xi_R}(o,w)$. The second term is small, uniformly in $w$, once $R$ is
large, by Lemma~\ref{lemma:angles}. For fixed $R$, the first term tends to $\pi$ as $x'\to \xi$,
because the direction at $\xi_R$ toward $x'$ converges to the direction toward $\xi$, which is
the outward direction of the ray through $\xi_R$. So by Lemma~\ref{lemma:area}: for every
$\epsilon>0$ there is $R_0$ such that for each $R\ge R_0$ there is a neighborhood $U$ of $\xi$ in
$\cM$ with $|c(\xi_R,x',w)|\le\epsilon$ for all $x'\in U\cap \tM$ and all such $w$.

Now let $(x,y,z)$ be as in the statement, and choose $\alpha_0$ and $S$ so that the finite
vertices are within $S$ of $o$ and the directions at $o$ of distinct ideal vertices are at least
$3\alpha_0$ apart. Given $\epsilon$, choose $R$ large, and then open neighborhoods $U_x,U_y,U_z$ of
the ideal vertices, so small that every point of one of them makes an angle at least $\alpha_0$
at $o$ with the other ideal vertices. For a finite vertex, say $x\in\tM$, set $U_x:=\lbrace
x\rbrace$. For $x'\in U_x$, $y'\in U_y$, $z'\in U_z$ in $\tM$, use (\ref{equation:move_vertex}) to
replace $x'$ by $x_R$, then $y'$ by $y_R$, then $z'$ by $z_R$ (a finite vertex is left alone, since
then $x'=x=x_R$). Each step changes $c$ by the values of two triangles of the kind just discussed,
so by the previous paragraph
$$|c(x',y',z')-c(x_R,y_R,z_R)|\le 6\epsilon.$$
Thus any two triples in $U_x\times U_y\times U_z$ have values of $c$ within $12\epsilon$ of each
other. This proves that the limit exists and is independent of the sequences, and also that the
extension varies by at most $12\epsilon$ on $U_x\times U_y\times U_z$ (in which the finite vertices
are fixed); this gives the continuity in the ideal vertices. The remaining properties pass to the
limit.
\end{proof}

\begin{lemma}[shared endpoints]\label{lemma:shared_endpoints}
If the axes of two nontrivial elements $g,h \in G$ have an endpoint in common, then $g$ and $h$
generate a cyclic group.
\end{lemma}
\begin{proof}
Replacing $g$ and $h$ by their inverses if necessary, we may assume both translate toward the
common endpoint $\xi$. Asymptotic rays in $\tM$ stay a bounded distance apart, so if $o$ is on the
axis of $g$, there is a constant $C$ such that $d(g^mo,h^no)\le C$ whenever $m,n>0$ and the
translation distances $m\ell_g$ and $n\ell_h$ differ by at most $\ell_g+\ell_h$; there are
infinitely many such pairs $(m,n)$. Thus $d(o,g^{-m}h^no)\le C$ for all of them, and since $G$ acts
properly discontinuously, two different pairs give the same element: $g^{-m}h^n=g^{-m'}h^{n'}$.
Then $g^{m'-m}=h^{n'-n}$ with $m \ne m'$ (as $G$ is torsion-free), so $g$ and $h$ have a common
power, and hence a common axis. The group $\langle g,h\rangle$ acts freely on this line by
translations (an isometry of a line reversing its orientation, or fixing it pointwise, would have
a fixed point), so it is a discrete subgroup of $\R$, hence cyclic.
\end{proof}

\end{document}